\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,longtable,array}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem,colonequals}
\hypersetup{pdftitle={A computer-assisted proof of Arratia's one-prime coupling conjecture},
 pdfauthor={Research draft}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\DeclareMathOperator{\lcm}{lcm}
\setlist{nosep}
\title{On the Dependence in the Prime Factorization of a Uniformly Random Integer}
\author{Research draft}
\date{Revised December 23, 2026}
\begin{document}
\maketitle

\begin{abstract}
How much dependence is there among the prime factors of a uniformly chosen random integer?

Let $N$ be uniformly distributed on $\{1,\ldots,n\}$, and let $M=\prod_{p\leq n}p^{Z_p}$, where the \(Z_p\) are independent geometric random variables satisfying $\mathbb P(Z_p\geq a)=p^{-a}$ for all integers $a\geq0$, and the product is over all primes $p\leq n$.

Arratia showed that the minimum expected number of insertions and deletions of prime factors of $N$ needed to transform $N$ into $M$, over all couplings of $N$ and $M$, is $2+o(1)$ as $n\to\infty$. Arratia conjectured in 2002 that, for every positive integer $n$, there exists a coupling in which at most one deletion is needed for this transformation.

We prove this conjecture. Equivalently, we construct a coupling satisfying $N\mid MP$ almost surely, where $P$ is either $1$ or a prime and may depend on $N$ and $M$. 

We also provide a formalization of the theorem in Lean 4.
\end{abstract}

\tableofcontents

\section{Lean Formalization}


\paragraph{Lean formalization.}
Theorem~\ref{thm:arratia-one-prime} has been formally verified in
Lean~4~\cite{lean4} with Mathlib~\cite{mathlib}. The Lean source files and verification scripts are
available on GitHub~\cite{arratia-lean}.
\begin{center}
\url{https://github.com/sheilman77/prime_factorizations_formal}
\end{center}
\noindent
In \path{Arratia/OnePrime.lean}, the theorem
\texttt{Arratia.arratia\_one\_prime} bounds the number of missing prime
factors. We prove its equivalence to Arratia's Conjecture~1~\cite[\S2.2]{arratia2013} on
page~\pageref{sec:lean-equivalence}. The theorem
\texttt{Arratia.onePrimeWithMultiplier} also gives the multiplier
explicitly. Both proofs reduce the problem to
\eqref{eq:semiprime-master-inequality}, which they establish by
different estimates (Appendix~\ref{sec:lean-verification}).

\section{The coupling theorem and an exact finite criterion}
\label{sec:semiprime-hall-foundation}

Let $v_p(m)$ be the exponent of the prime $p$ in $m\in\Z$, and
$t_+=\max(t,0)$, $\forall$ $t\in\mathbb{R}$. Throughout, $p$ and $q$ denote primes;
sums and products over these indices are over primes unless stated
otherwise.

\begin{theorem}[Arratia's one-prime coupling]
\label{thm:arratia-one-prime}
For every integer $n\ge1$ there is a coupling of an integer $N$, uniform
on $[n]=\{1,\ldots,n\}$, with mutually independent nonnegative
integer-valued random variables
$(Z_p)_{p\le n}$ indexed by the primes, such that
\[
 \Pr(Z_p\ge a)=p^{-a}\quad(a=0,1,2,\ldots),\qquad
 \sum_{p\le n}\bigl(v_p(N)-Z_p\bigr)_+\le1
 \quad\text{almost surely}.
\]
Equivalently, with $M=\prod_{p\le n}p^{Z_p}$, there is a random
$P\in\{1\}\cup\{p\le n:p\text{ prime}\}$ for which $N\mid MP$
almost surely. One can take $P=1$ when $N\mid M$, and otherwise take
$P$ to be the unique prime with $v_P(N)>Z_P$.
\end{theorem}

\paragraph{Description of the coupling used to Prove Theorem \ref{thm:arratia-one-prime}.}

\begin{itemize}
\item[(i)] We first sample the independent geometric random variables $Z_p$
and form $M\colonequals\prod_{p\leq n}p^{Z_p}$. 
\item[(ii)] Write the prime factors of $M$
in nondecreasing order, counting multiplicities. Beginning with
$1$, multiply these factors successively until including the next
factor would cause the product to exceed $n$. Denote the resulting
integer by $J_n$. Thus
\[
    J_n\leq n,\qquad J_n\mid M.
\]
\item[(iii)] We then randomly choose a divisor of $J_n$ and multiply it by
either $1$ or a single prime $P$, obtaining an integer $N\leq n$.  (The choice of randomness will be detailed later.)

\end{itemize}
By construction,
\[
    N\mid J_nP\mid MP.
\]
For example, if $n=12$ and $M=18=2\cdot3\cdot3$, then $J_n=6$.
One possible choice is $N=12$, obtained by multiplying $6$ by $P=2$.

The difficulty is to make $N$ uniformly distributed on
$\{1,\ldots,n\}$. To see how this becomes a matching problem,
consider two copies of $\{1,\ldots,n\}$. Give each integer $j$
on the left probability mass $\Pr(J_n=j)$, and require each integer
$k$ on the right to receive probability mass $1/n$. Allow mass
to move from $j$ to $k$ precisely when deleting at most one prime
factor from $k$ leaves a divisor of $j$.

By the weighted version of Hall's marriage theorem~\cite{hall1935,gale1957}, such a
redistribution is possible if and only if every collection of
integers on the right has access to enough probability mass on
the left. The main work of this paper is to establish these
inequalities. We reduce them to a problem of fractionally
orienting the edges of a graph whose vertices are primes and
whose edges correspond to products of two primes. We then use
estimates from analytic number theory to prove that the required
fractional orientation exists.

Once these inequalities are established, the coupling can be
constructed by solving a finite maximum-flow problem, as described
in Section~\ref{sec:semiprime-prefix-source}.

\paragraph{Comparison with earlier couplings.}
Our construction has some similarities with the couplings of
Arratia~\cite{arratia2013} and Haddad and
Koukoulopoulos~\cite{HK2025}. In each case, one constructs a
random integer by retaining a collection of prime factors and
inserting at most one additional prime.

In the construction described in Section~1.2 of
\cite[eq.~(9)]{arratia2013}, Arratia considers a size-biased ordering of
the prime factors of the independent geometric model and retains
an initial segment whose product $J$ is at most $n$. He then
chooses an additional factor $P$ uniformly from the set consisting
of $1$ and the primes at most $n/J$. The resulting integer $JP$
has total variation distance
\[
    O\left(\frac{\log\log n}{\log n}\right)
\]
from the uniform distribution on $\{1,\ldots,n\}$. A subsequent
modification produces an exactly uniform integer, at the expense
of an exceptional event on which the desired divisibility
condition may fail.

Haddad and Koukoulopoulos~\cite[Theorem~1, Proposition~2.4 and~(2.6)]{HK2025} refined a related
construction of Arratia involving the Poisson--Dirichlet process.
One of their key innovations was to choose the additional prime
$p$ with probability proportional to $\log p$. They obtained
a total variation error of $O(1/\log n)$ for their intermediate
integer and thereby resolved Arratia's Conjecture~2~\cite[eq.~(80)]{arratia2013} concerning
the approximation of the logarithms of the prime factors of a
uniform random integer by a Poisson--Dirichlet process.

Our construction differs in two important respects. First, we
arrange the prime factors of $M$ in nondecreasing order.
Second, having formed the initial product $J_n$, we allow
ourselves to discard additional prime factors before inserting
the extra prime. Thus we seek a representation
\[
    N=DP,\qquad D\mid J_n,
\]
where $P$ is either $1$ or a prime. This additional freedom
allows us to obtain the uniform distribution exactly, while
preserving the divisibility condition $N\mid MP$ almost surely.
We determine the required probabilities by means of a finite
transportation problem.

In fact, we prove a stronger statement. When $N$ is composite,
the prime deleted from $N$ can always be chosen from among its
two largest prime factors, counting multiplicities. Moreover,
the conditional distribution of this choice given $N$ can be
taken to be independent of $n$; see
Section~\ref{sec:semiprime-deletion-kernel}.

\subsection*{AI Usage Statement}

The proof and formalization were generated by ChatGPT Astra 6.3.

\subsection*{Equivalence of Arratia's Conjecture 1 and the Lean statement}
\label{sec:lean-equivalence}
\addcontentsline{toc}{subsection}{Equivalence of Arratia's Conjecture 1 and the Lean statement}

\noindent\textbf{Proposition.}
\emph{For each $n\ge1$, Arratia's Conjecture~1 at $n$
\cite[eqs.~(12) and~(27)]{arratia2013} is equivalent to the conclusion
of \texttt{Arratia.arratia\_one\_prime} at $n$.}

\begin{proof}
Both statements require $N$ to be uniform on $[n]$ and the $Z_p$,
for primes $p\le n$, to be mutually independent with
$\Pr(Z_p\ge a)=p^{-a}$ for integers $a\ge0$. Neither requires $N$ to be
independent of the exponents. Put $M=\prod_{p\le n}p^{Z_p}$.
Arratia asks for a prime $P$ such that $N\mid MP$ always.
Lean asks for a probability measure on the discrete space $\N\times\N$
and measurable $N,Z_p$ with the stated laws and
\[
 \Delta:=\sum_{p\le n}\bigl(v_p(N)-Z_p\bigr)_+\le1
 \quad\text{almost surely}.
\]
Indeed, \texttt{Nat.factorization} gives the prime exponents, and
subtraction in $\N$ truncates at zero.

\smallskip
\noindent\textit{The pointwise identity.}
Fix an outcome with $1\le N\le n$. Set $g=\gcd(N,M)$ and $D=N/g$.
Since $\gcd(D,M/g)=1$, every positive integer $r$ satisfies
\[
 N\mid Mr\quad\Longleftrightarrow\quad D\mid (M/g)r
 \quad\Longleftrightarrow\quad D\mid r.
\]
All prime factors of $N$ are at most $n$. Since $v_p(M)=Z_p$ for
$p\le n$, unique factorization gives
\[
 D=\prod_{p\le n}p^{\,v_p(N)-\min\{v_p(N),Z_p\}}
   =\prod_{p\le n}p^{(v_p(N)-Z_p)_+}.
\]
Thus $\Delta$ counts the prime factors of $D$ with multiplicity.

\smallskip
\noindent\textit{From Arratia to Lean.}
If $N\mid MP$ with $P$ prime or $1$, then $D\mid P$, so $D=1$ or $D=P$.
Hence $\Delta\le1$. Use the law of
$(M,N)$ on $\N\times\N$. At $(m,k)$ use $k$ for $N$ and $v_p(m)$
for $Z_p$, setting the latter to zero if $m=0$. These measurable
functions recover the original joint law since $M\ge1$ and
$v_p(M)=Z_p$. In particular, independence and all tail probabilities
are preserved.

\smallskip
\noindent\textit{From Lean to Arratia.}
Restrict to the probability-one event where $1\le N\le n$ and
$\Delta\le1$. This preserves the joint law. If $\Delta=1$, then
$D$ is the unique deficient prime and $D\le n$. If $\Delta=0$,
then $D=1$. In both cases $N\mid MD$, so $P=D$ gives the multiplier
in Theorem~\ref{thm:arratia-one-prime}. For Arratia's prime-only
formulation, replace $P=1$ by $P=2$ wherever $N\mid M$.
Divisibility now holds everywhere. This also covers $n=1$, since
Arratia imposes no upper bound on the extra prime.
\end{proof}

\paragraph{Proof strategy.}
The proof uses an exact Hall inequality~\cite[\S2.2]{arratia2013} and then reduces that inequality
to a graph on primes. The estimates in the subsequent sections verify
that graph condition. We give the finite reduction in full, including a
rational construction of the resulting coupling.

Let $\mu_n$ be the law of the independent-geometric integer $M$ above.
A set $D\subseteq\mathbb N$ is a divisibility downset if $d\mid m\in D$
implies $d\in D$, and write
\[
 D^+=D\cup\{pd:d\in D,\ p\text{ prime}\}.
\]
For a divisibility upset $U$, define
\[
 C(U)=\{m\in U:m/p\in U\text{ for every prime }p\mid m\}.
\]
The explicit requirement $m\in U$ includes the case $m=1$ without a
vacuous-condition ambiguity. We write $\mu(U)=\mu_n(U)$ whenever the
cutoff is fixed.

\begin{proposition}[Exact weighted Hall criterion]
\label{prop:semiprime-exact-hall}
For a fixed $n$, the following assertions are equivalent:
\begin{enumerate}
 \item The one-prime coupling in Theorem~\ref{thm:arratia-one-prime}
 exists at cutoff $n$.
 \item Every divisibility downset $D$ satisfies
 \begin{equation}
  \mu_n(D)\le\frac{|D^+\cap[n]|}{n}.
  \label{eq:semiprime-hall-downset}
 \end{equation}
 \item Every divisibility upset $U$ satisfies
 \begin{equation}
  \frac{|C(U)\cap[n]|}{n}\le\mu_n(U).
  \label{eq:semiprime-hall-core}
 \end{equation}
\end{enumerate}
Moreover, these conditions yield the coupling by a finite integer
max-flow calculation followed by independent geometric tail sampling.
\end{proposition}

\begin{proof}
If $M\in D$ and $N\mid MP$, then either $N\mid M$, or $P\mid N$
and $N/P\mid M$. Downward closure therefore gives $N\in D^+$.
Taking probabilities proves the first assertion implies
\eqref{eq:semiprime-hall-downset}. For $D=U^c$, the identity
\[
 [n]\setminus D^+=C(U)\cap[n]
\]
shows that the second and third assertions are equivalent.

For sufficiency, put
\[
 k_p=\max\{k:p^k\le n\},\qquad
 L_n=\operatorname{lcm}(1,\ldots,n)=\prod_{p\le n}p^{k_p},
 \qquad X_p=\min(Z_p,k_p),
 \qquad S=\prod_{p\le n}p^{X_p}.
\]
For $n=1$ the products are empty and the construction is deterministic.
For $n\ge2$, the source $S$ takes values in the finite divisor set
$\mathcal S_n=\{s:s\mid L_n\}$. Its coordinate probabilities are exactly
\begin{equation}
 \Pr(X_p=e)=
 \begin{cases}
 (1-1/p)p^{-e},&0\le e<k_p,\\
 p^{-k_p},&e=k_p.
 \end{cases}
 \label{eq:semiprime-cap-probabilities}
\end{equation}
The $X_p$ are mutually independent. In particular, every atom of $S$
has rational probability with denominator dividing $L_n$.

Join a source $s\in\mathcal S_n$ to a target $m\in[n]$ precisely when
\[
 \sum_{p\le n}(v_p(m)-v_p(s))_+\le1.
\]
Equivalently, either $m\mid s$ or $m/p\mid s$ for some prime $p\mid m$.
Capping preserves this compatibility exactly, since
$v_p(m)\le k_p$ for every target.

Let $A\subseteq\mathcal S_n$, and let $D_A$ be its closure under taking
divisors. If a target is compatible with a divisor of $s$, it is also
compatible with $s$. Thus $A$ and $D_A$ have the same target neighborhood,
denoted $\Gamma(A)=\Gamma(D_A)$, while
$\Pr(S\in A)\le\Pr(S\in D_A)$. Pull $D_A$ back to the full integers by
\[
 \widehat D_A=\{m\in\mathbb N:\gcd(m,L_n)\in D_A\}.
\]
This is a downset. It satisfies
$\mu_n(\widehat D_A)=\Pr(S\in D_A)$, and, because every target and its
prime-deletion quotients divide $L_n$,
\[
 \widehat D_A^+\cap[n]=\Gamma(D_A)=\Gamma(A).
\]
Consequently, \eqref{eq:semiprime-hall-downset} gives the finite weighted
Hall inequalities~\cite[Feasibility Theorem, p.~1075]{gale1957}
\begin{equation}
 \Pr(S\in A)\le\frac{|\Gamma(A)|}{n}
 \qquad(A\subseteq\mathcal S_n).
 \label{eq:semiprime-finite-weighted-hall}
\end{equation}

For clarity, the finite flow argument can be carried out with integers.
Set $Q=L_n$, and form a network with a source vertex $o$, the vertices
$s\in\mathcal S_n$, the vertices $m\in[n]$, and a sink vertex $t$.
The capacities are
\[
 o\longrightarrow s:\ Q\Pr(S=s),\qquad
 s\longrightarrow m:\ Q\quad\text{when compatible},\qquad
 m\longrightarrow t:\ Q/n.
\]
They are all integers. Indeed, each factor in
\eqref{eq:semiprime-cap-probabilities}, multiplied by $p^{k_p}$, equals
$(p-1)p^{k_p-e-1}$ for $e<k_p$, and equals $1$ for $e=k_p$;
also $n\mid L_n$.

Every cut has capacity at least $Q$. A cut crossing a compatibility edge
already has capacity at least $Q$. Otherwise, if $A$ is the set of source
states on the $o$ side, all of $\Gamma(A)$ must lie on that side as well.
Its capacity is therefore at least
\[
 Q\bigl(1-\Pr(S\in A)\bigr)+\frac Qn|\Gamma(A)|\ge Q
\]
by \eqref{eq:semiprime-finite-weighted-hall}.
The integer max-flow/min-cut theorem~\cite[\S\S1--2]{ford-fulkerson1957} gives an integer flow of value $Q$.
All arcs out of $o$ and all arcs into $t$ are saturated, since their total
capacities are both $Q$. Dividing the flow on $s\to m$ by $Q$ produces a
joint law of $(S,N)$ with the required source distribution, the uniform
target distribution, and compatibility almost surely. In particular,
the final transport does not require any irrational edge weights.

Finally restore the uncapped source. Conditional on the coupled cap
vector $X$, set $Z_p=X_p$ when $X_p<k_p$. When $X_p=k_p$, sample
independently a geometric variable $G_p$ with
$\Pr(G_p\ge a)=p^{-a}$, and set $Z_p=k_p+G_p$.
These are exactly the conditional geometric tails. Together with
\eqref{eq:semiprime-cap-probabilities}, they give the original product
law of the entire vector $(Z_p)_{p\le n}$, preserving its mutual
independence. Increasing the capped source exponents preserves the
compatibility with $N$; in fact it preserves every deficit because the
target exponent never exceeds $k_p$.
If a deficit remains, the sum of its positive integer values is at most
one, so there is exactly one deficient prime, with deficit one. The
choice of $P$ stated in the theorem now gives $N\mid MP$.
\end{proof}

The full and empty upsets satisfy \eqref{eq:semiprime-hall-core}
immediately. Hence the remaining proof may restrict to proper nonempty
upsets. This criterion imposes no bound on their number of minimal
generators, their prime support, their overlaps, or their exponents.

\section{A reduction to a graph on primes}
\label{sec:semiprime-reduction}

Write $P^-(m)$ and $P^+(m)$ for the least and largest prime factors,
and $\Omega(m)$ for the number of prime factors counted with
multiplicity. Set $P^-(1)=\infty$ and $P^+(1)=1$.
For a prime $p$, define
\[
 \alpha_p=\prod_{q<p}\left(1-\frac1q\right),\qquad
 \Phi(y,p-)=\#\{m\le y:P^-(m)\ge p\}.
\]
Also define
\[
 C_p(y)=\#\{m\le y:P^-(m)\ge p,\ \Omega(m)\ge2\}.
\]
Thus, when $y\ge p$,
\begin{equation}
 C_p(y)=\Phi(y,p-)-1-\pi(y)+\pi(p-).
 \label{eq:semiprime-composite-count}
\end{equation}
All counting functions at real arguments include the positive integers not
exceeding that argument. We write $\pi(t)$ for the number of primes at
most $t$ and $\vartheta(t)=\sum_{q\le t}\log q$; a minus sign, as in
$\pi(t-)$ or $\vartheta(t-)$, denotes the left limit.

For $x\ge1$, form a finite graph whose vertices are the primes at most
$x$, with one edge $pq$ whenever $p\le q$ and $pq\le x$. The edge
$p^2$ is a loop. Give vertex $p$ the capacity
\begin{equation}
 c_p(x)=\frac{x\alpha_p}{p}-C_p(x/p).
 \label{eq:semiprime-capacity}
\end{equation}
Each edge has unit demand, to be divided nonnegatively between its endpoints;
a loop assigns its entire unit to its only endpoint. A feasible fractional
orientation means that the total assigned to each vertex is at most its
capacity.

\begin{theorem}[Semiprime reduction]
\label{thm:semiprime-reduction}
Suppose the graph with capacities \eqref{eq:semiprime-capacity} admits a
feasible fractional orientation for every real $1\le x\le n$. Then
Arratia's one-prime coupling exists at the cutoff $n$.
\end{theorem}
\begin{proof}
By the Hall formulation, it suffices to prove
$|C(U)\cap[n]|\le n\mu(U)$ for every proper nonempty divisibility upset
$U$. Write integers as words of prime factors in nondecreasing order,
with multiplicities included.

A \emph{first-entry prefix} is a word with product $rp$ such that
$r\notin U$, $rp\in U$, and $p\ge P^+(r)$; set $P^+(1)=1$.
Every proper prefix of $r$ is outside $U$, since it divides $r$.
For a first-entry prefix $rp\le n$, the event that the geometric source
word begins with that prefix has probability
\begin{equation}
 \frac{\alpha_p}{rp}.
 \label{eq:semiprime-cylinder-mass}
\end{equation}
Indeed, coordinates at primes below $p$ must equal their specified
multiplicities, while the $p$ coordinate only needs to be at least its
specified multiplicity. Two different first-entry prefixes cannot occur
on the same word. Their cylinder events are therefore disjoint and are
contained in $U$.

Assign each integer $m\in C(U)\cap[n]$ to its unique first-entry prefix
$rp$. There is at least one prime factor after that prefix: otherwise
$m=rp$ and $m/p=r\notin U$, contrary to the core condition.

First consider targets whose remaining word contains at least two factors.
For a fixed prefix $rp$, the number of such targets is at most
$C_p(n/(rp))$. This bound includes all possible composite remainders,
whether or not their resulting targets satisfy the other core conditions.

The other targets have the form $m=rpq$, with $p\le q$.
The core condition, applied to deletion of $p$, gives $rq\in U$.
Since $r\notin U$ and every prime factor of $r$ is at most $p\le q$,
both $rp$ and $rq$ are first-entry prefixes with the same preceding word
$r$. This observation includes the loop case $p=q$.

For each fixed $r\notin U$ with $r\le n$, let
\[
 T_r=\{p\le n/r:p\text{ prime},\ p\ge P^+(r),\ rp\in U\}.
\]
The targets with exactly one remaining prime and preceding word $r$
inject into the edges induced by $T_r$ in the graph at $x=n/r$.
If the orientation is feasible, the number of those edges is at most
$\sum_{p\in T_r}c_p(n/r)$: sum their unit demands, then bound each
vertex's contribution by its total load in the full graph.
After adding the composite-remainder bounds, the number of all core
targets assigned to this $r$ is consequently at most
\begin{align*}
 \sum_{p\in T_r}\bigl(C_p(n/(rp))+c_p(n/r)\bigr)
 &=n\sum_{p\in T_r}\frac{\alpha_p}{rp}.
\end{align*}
Finally sum over $r$. Disjointness of the first-entry cylinders and
\eqref{eq:semiprime-cylinder-mass} show that the result is at most
$n\mu(U)$, as required.
\end{proof}

This reduction imposes no restriction on the number of minimal generators,
their degrees, their overlaps, or the number of primes involved. The graph
condition is sufficient; the proof does not require it to be necessary.
It is enough to verify integer $x$, because the graph and all rough counts
are constant between consecutive integers and the capacities increase
linearly with $x$.

\section{An explicit fractional orientation}
\label{sec:semiprime-explicit-orientation}
Set $C=11/10$. For $p<q$, assign the following fractions of edge $pq$:
\[
 \text{to }q:\quad\frac{\alpha_q\log p}{C},\qquad
 \text{to }p:\quad1-\frac{\alpha_q\log p}{C}.
\]
Assign a loop entirely to its vertex. These fractions lie in $[0,1]$.
Indeed, the Euler product contains the reciprocals of all positive
integers below $q$, so
\[
 \alpha_q^{-1}\ge H_{q-1}:=\sum_{m=1}^{q-1}\frac1m
       \ge\log q>\log p.
\]

Write $y=x/p$ and $L=\log p$. If $p>\sqrt x$, then $C_p(y)=0$,
there is no loop, and the load at $p$ is
\[
 \ell_p(x)=\frac{\alpha_p}{C}\vartheta(y)
 <\frac{1.017}{C}\alpha_p y<c_p(x),
\]
using Rosser--Schoenfeld's global estimate~\cite[(3.32)]{rough-RS1962}
$\vartheta(t)<1.01624t<1.017t$. Thus these vertices are handled at every
cutoff without a finite check.

For $p\le\sqrt x$, all primes smaller than $p$ are neighbors of $p$,
and the load is exactly
\begin{equation}
 \ell_p(x)=\pi(y)-\pi(p-)
       -\frac L C\sum_{p<q\le y}\alpha_q
       +\frac{\alpha_p}{C}\vartheta(p-).
 \label{eq:semiprime-exact-load}
\end{equation}
Combining this with \eqref{eq:semiprime-composite-count} shows that
$\ell_p(x)\le c_p(x)$ is equivalent to the single arithmetic inequality
\begin{equation}
 \boxed{\quad
 \Phi(y,p-)-y\alpha_p
 \le1+\frac{\log p}{C}\sum_{p<q\le y}\alpha_q
             -\frac{\alpha_p}{C}\vartheta(p-),
 \quad y\ge p.\quad}
 \label{eq:semiprime-master-inequality}
\end{equation}
The subsequent analytic and exact-arithmetic verifications concern
precisely this inequality. For a fixed $p$, between consecutive integer
values of $y$ its left side decreases linearly and its right side is
constant. Hence integer $y$ suffice for every finite verification.

\section{Explicit analytic inputs and conventions}
\label{sec:semiprime-prime-inputs}

All logarithms are natural. The functions $\pi(t)$ and
$\vartheta(t)=\sum_{q\le t}\log q$ include the endpoint; a minus sign
on a prime cutoff means that prime is excluded from the sieve, so
$\Phi(x,p-)$ counts integers having no prime divisor smaller than $p$.
We also write $\Phi(x,z)$ for the strict rough count with all prime
divisors greater than a real $z$. Thus $\Phi(x,z-)$ includes a prime
equal to $z$, when there is one. The integer $1$ is counted whenever the first argument is at least $1$.
All terminating decimal constants used below denote exact rationals.
We write $\gamma$ for the Euler--Mascheroni constant and $\varphi$ for
Euler's totient function.

The following explicit estimates suffice. Their ranges are recorded
to make every use of a prime estimate explicit; the finite additional
checks are supplied with the certificate.
\begin{enumerate}
\item Rosser--Schoenfeld~\cite[(3.5), (3.6), (3.24), (3.32)]{rough-RS1962} give
\[
 \vartheta(t)<1.01624t<1.017t\quad(t>0),\qquad
 \sum_{q\le t}\frac{\log q}{q}<\log t\quad(t>1),
\]
and
\[
 \frac{t}{\log t}<\pi(t)\quad(t\ge17),\qquad
 \pi(t)<1.256\frac{t}{\log t}\quad(t>1).
\]
Their product estimates~\cite[(3.25), (3.26)]{rough-RS1962} are
\begin{align}
 \prod_{q\le t}\left(1-\frac1q\right)
 &>\frac{e^{-\gamma}}{\log t}
          \left(1-\frac1{2\log^2t}\right) &&(t\ge285),
 \label{eq:proof-mertens-lower}\\
 \prod_{q\le t}\left(1-\frac1q\right)
 &<\frac{e^{-\gamma}}{\log t}
          \left(1+\frac1{2\log^2t}\right) &&(t>1).
 \label{eq:proof-mertens-upper}
\end{align}
For the strict product $\alpha_p$, the upper bound must therefore be
multiplied by $p/(p-1)$. The lower bound can be used without that
factor. We use $0.5614<e^{-\gamma}<9/16$; the accompanying rational
series checks also verify these two elementary bounds.

\item The sharper global estimate
\begin{equation}
 \vartheta(t)<(1+2.3\cdot10^{-8})t\qquad(t>0)
 \label{eq:proof-sharp-theta-upper}
\end{equation}
follows from Lichtman--Pomerance~\cite[Proposition~2.1]{rough-LichtmanPomerance2018}
for $t\ge1427$ and the exact checks of $\vartheta(q)<q$ at the
$224$ primes below $1427$ in Appendix~\ref{sec:proof-certified-rough-base}.
That proposition also gives
\[
 0.05\sqrt t\le t-\vartheta(t)\le1.95\sqrt t
 \qquad(1427\le t\le10^{19}).
\]
Its lower domain endpoint matters when taking left limits; the finite
bootstrap below supplies its own exact check at the smaller primes.
We also use
\begin{equation}
 |\vartheta(t)-t|\le\frac{0.2t}{\log^2t}
 \qquad(t\ge3{,}594{,}641).
 \label{eq:proof-theta-error}
\end{equation}
This bound appears in Dusart~\cite[Theorem~5.2]{rough-Dusart2010};
an independent corrected proof is given in
Broadbent--Kadiri--Lumley--Ng--Wilk~\cite[Corollary~11.2]{broadbent2021}.

\item Dusart's prime-counting estimates give
\begin{align}
 \pi(t)&\ge \frac{t}{\log t-1} &&(t\ge5394),
 \label{eq:proof-pi-denominator}\\
 \pi(t)&\ge\frac{t}{\log t}
       \left(1+\frac1{\log t}+\frac2{\log^2t}\right)
       &&(t\ge88789),\label{eq:proof-pi-lower}\\
 \pi(t)&\le\frac{t}{\log t}
       \left(1+\frac1{\log t}+\frac{2.53816}{\log^2t}\right)
       &&(t>1).\label{eq:proof-pi-upper}
\end{align}
See \cite[Theorem~6.9, (6.6)]{rough-Dusart2010} for
\eqref{eq:proof-pi-denominator} and
\cite[Corollary~5.2]{rough-Dusart2018} for the latter two bounds.
Their validity despite the issue in an earlier zero-density argument
is explained in \cite[p.~125, footnote~2]{rough-Fan2024} (see also \cite[Lemmas~3.2--3.4]{berkane-dusart2016}).

\item The initial rough-number bound needed below is
\[
 \Phi(X,a-)\le .57163X/\log a
 \quad(a\ge1000,\ a^2\le X\le a^3).
\]
Appendix~\ref{sec:proof-certified-rough-base} proves this estimate
directly from the prime bounds above, with exact rational certificates.
The use of real cutoffs in this estimate is important in
the finite-prime Buchstab induction. That induction is supplied in
Section~\ref{sec:semiprime-finite}, including its uniform error.
\end{enumerate}

\subsection{The explicit Selberg estimates used in the tails}
For a prime $p\ge241$, let $L=\log p$.
Appendix~\ref{sec:self-contained-selberg} proves the needed Selberg
upper bound directly, including its weights, strict cutoffs, and both
remainder constants. The formulation agrees with
\cite[equations (5)--(9)]{rough-FanPomerance2023}.
It gives the following two consequences for $\epsilon>0$ and appropriate $D$,
provided the displayed value of $f$ is smaller than one:
\begin{align}
 \Phi(y,p-)&\le\frac{y\alpha_p}{1-f}+DL^2,
 &f&=D^{-\epsilon}\prod_{q<p}
       \left(1+\frac{q^{2\epsilon}-1}{q}\right),
 &1<D<y;\label{eq:proof-selberg-all}\\
 \Phi(y,p-)&\le\frac{y\alpha_p}{1-f}+\frac15DL^2,
 &f&=D^{-\epsilon}\prod_{7\le q<p}
       \left(1+\frac{q^{2\epsilon}-1}{q}\right),
 &1<D<4y/15.\label{eq:proof-selberg-30}
\end{align}
For the first estimate, sieve all integers through $y$ by the primes
less than $p$. For the second, start with integers coprime to $30$,
whose count differs from $4y/15$ by at most $14/15$, and then sieve
by the primes in $[7,p)$. The product of the omitted factors in the
remainder estimate is $3/14$, giving $(14/15)(3/14)=1/5$.
Omitting the endpoint prime $p$ only decreases that remainder.

For clarity, the sieve denominator has the form
\[
 J=\sum_{\substack{d<\sqrt D\\d\mid\prod_{q\in\mathcal P}q}}
           \frac1{\varphi(d)}.
\]
Writing $V=\prod_{q\in\mathcal P}(1-1/q)$, the elementary Rankin
bound on the omitted terms gives $JV\ge1-f$. Thus the main term
$X/J$ is at most $XV/(1-f)$, and in both choices $XV=y\alpha_p$.
All subsequent choices verify $f<1$ and the stated restrictions on $D$.

\section{The low-ratio region and a uniform tail}

\subsection{The low-\texorpdfstring{$u$}{u} region of the semiprime orientation}
\label{sec:semiprime-low-u}

Write
\[
 \alpha_p=\prod_{q<p}(1-1/q),\qquad
 c_p(x)=\frac{x\alpha_p}{p}-C_p(\lfloor x/p\rfloor),
 \qquad C=\frac{11}{10}.
\]
For an edge $pq\le x$ with $p<q$, assign the fraction
$\alpha_q\log p/C$ to $q$ and the remainder to $p$; assign a loop
entirely to its vertex. These are valid fractions: the Euler product
gives
\[
 \alpha_q^{-1}\ge\sum_{m<q}\frac1m\ge\log q,
 \qquad 0\le\frac{\alpha_q\log p}{C}<\frac1C<1.
\]

In this subsection, put $y=x/p$ and $u=\log y/\log p$.

\begin{proposition}[The range $1\le u\le2$]
For every real $x\ge1$ and prime $p\ge241$ satisfying
\[
 p\le y:=x/p\le p^2,
\]
the load of this orientation at $p$ is strictly smaller than $c_p(x)$.
\end{proposition}

\begin{proof}
Put $L=\log p$. The explicit Mertens lower bound of
Rosser--Schoenfeld \cite[(3.25)]{rough-RS1962}, valid for real
arguments at least $285$, and $e^{-\gamma}>2807/5000$ give, for every prime
$q\ge285$,
\[
 \alpha_q\log q\ge e^{-\gamma}
       \left(1-\frac1{2\log^2q}\right)
 >\frac{2807}{5000}\frac{49}{50}
 >\frac{11}{20}=\frac C2,
\]
because $\log q>5$. The remaining primes
$241,251,257,263,269,271,277,281,283$ are checked directly:
exact rational Euler products and rational lower bounds for their
logarithms give $\alpha_q\log q>277/500>11/20$ in each case.
These nine comparisons are included in the accompanying constants
checker. Thus $\alpha_q\log q>0.55$ holds for every prime $q\ge241$.
Use also the global estimate
\cite[(3.32)]{rough-RS1962}
$\vartheta(t)<1.01624t<1.017t$.

For $q>p$, the elementary square inequality
$(\log q/L-1)^2\ge0$ yields
\[
 1-\frac L C\alpha_q
 \le1-\frac{L}{2\log q}
 \le\frac{\log q}{2L}.
\]
Since $p\le\sqrt x$, all primes below $p$ are neighbors of $p$.
The exact load is
\[
 \ell_p=\pi(y)-\pi(p-)
       -\frac L C\sum_{p<q\le y}\alpha_q
       +\frac{\alpha_p}{C}\vartheta(p-).
\]
Using $\vartheta(p)=\vartheta(p-)+L$, the preceding pointwise
inequality gives
\[
 \ell_p\le\frac12+\frac{\vartheta(y)}{2L}
       +\left(\frac{\alpha_p}{C}-\frac1{2L}\right)
          \vartheta(p-).
\]
The coefficient of $\vartheta(p-)$ is nonnegative. Therefore the
global upper bound for $\vartheta$ applies to both occurrences.
For $p\le y\le p^2$, one has $C_p(\lfloor y\rfloor)\le1$;
the only possible such composite is $p^2$ at the right endpoint.
Consequently
\[
 \begin{split}
 c_p(x)-\ell_p
 &\ge\left(\alpha_p-\frac{1.017}{2L}\right)(y-p)
   +\alpha_p\left(1-\frac{1.017}{C}\right)p-\frac32\\
 &\ge\frac{83}{2000}\frac p{\log p}-\frac32>\frac4{25}>0.
 \end{split}
\]
The omitted coefficient of $y-p$ is positive, since
$L\alpha_p>0.55>1.017/2$. Finally $p/\log p>40$ for $p\ge241$:
the function $t/\log t$ increases for $t>e$, and
$241/\log241>241/6>40$.
\end{proof}

The argument includes $y=p^2$ with its additional composite.
Apart from the nine constant checks above, this proof is uniform
throughout the parameter region.

\subsection{A uniform orientation tail for primes at least 241}
\label{sec:semiprime-tail-241}

Retain $C=11/10$, put $L=\log p$, $u=\log y/L$, and assume
$p\ge241$ and $u\ge15$. We prove
\[
 \Phi(y,p-)-y\alpha_p
 \le 1+\frac L C\sum_{p<q\le y}\alpha_q
       -\frac{\alpha_p}{C}\vartheta(p-).
\]

The Mertens bounds give
\[
 \alpha_q\log q>0.55\quad(q\ge241),\qquad L\alpha_p<0.6.
\]
The first bound was proved in the low-$u$ argument, including its
nine-prime endpoint check. For the second, use
\cite[(3.26)]{rough-RS1962}, valid for every real $x>1$, with the
strict-prime factor explicitly:
\[
 L\alpha_p
 <\frac9{16}\left(1+\frac1{2L^2}\right)\frac p{p-1}
 <\frac9{16}\frac{51}{50}\frac{241}{240}<\frac35.
\]

Apply the unpresieved Selberg bound
\eqref{eq:proof-selberg-all}, proved in
Appendix~\ref{sec:self-contained-selberg}, with
\[
 D=\frac{y}{10u^2L^3},\qquad\epsilon=1/L.
\]
Here $1<D<y$: the logarithm of $D$ increases in $L\ge5$ and
$u\ge15$, and at $(L,u)=(5,15)$ it is
$75-\log10-2\log15-3\log5>62$.
The prime $p$ is omitted from the sieving set, which only decreases
the remainder bound. The resulting estimate is
\[
 \frac{\Phi(y,p-)}y
 \le\frac{\alpha_p}{1-f}+\frac1{10u^2L},\qquad
 f=D^{-1/L}\prod_{q<p}
                \left(1+\frac{q^{2/L}-1}{q}\right).
\]
Rosser--Schoenfeld's $\sum_{q\le t}\log q/q<\log t$ for every
$t>1$ \cite[(3.24)]{rough-RS1962}, together with
$e^{2s}-1\le(e^2-1)s$ for $0\le s\le1$, gives
\[
 \log f
 \le-u+\frac{\log10+2\log u+3\log L}{L}+e^2-1
 <7.862-u+0.4\log u.
\]
Here $L>5$; the expression involving $L$ decreases for $L\ge5$
in the stated range. At $u=15$ this upper bound implies
$u^2f<0.6$, and $u^2f$ decreases thereafter because
$2.4/u-1<0$. Thus
\[
 u^2\frac f{1-f}<\frac{225}{374}<0.602,
 \qquad
 u^2\frac L y\bigl(\Phi(y,p-)-y\alpha_p\bigr)
 <0.6\cdot0.602+0.1=0.4612.
\]

On the other hand, $\pi(y)>y/\log y$ for $y\ge17$,
$\pi(p)<1.256p/L$ for $p>1$, and
$\vartheta(p-)<1.017p$ follow from
\cite[(3.5), (3.6), (3.32)]{rough-RS1962} and imply
\[
 \begin{split}
 \frac L y\left[\frac L C\sum_{p<q\le y}\alpha_q
            -\frac{\alpha_p}{C}\vartheta(p-)\right]
 &\ge\frac{0.55}{Cu^2}
 -\left(\frac{0.55\cdot1.256}{Cu}
        +\frac{0.6\cdot1.017}{C}\right)p^{1-u}\\
 &>\frac{0.4999}{u^2}.
 \end{split}
\]
Indeed the coefficient in parentheses is smaller than one, and
$u^2p^{1-u}\le225/241^{14}<10^{-4}$.
The final rational margin is
$0.4999-0.4612=387/10000>0$. This proves the orientation inequality,
even without its positive constant $1$.

\section{An explicit middle range for the semiprime orientation}
\label{sec:semiprime-middle-large}
Write $\Phi(x,z-)=\#\{m\le x:P^-(m)\ge z\}$, allowing a real
cutoff $z$, and put $L=\log z$, $u=\log x/L$. The following estimates
supply the middle range in the large-prime orientation argument.

\begin{proposition}[A sharper Buchstab bootstrap]
For $z\ge10^8$,
\begin{align}
 \Phi(x,z-)&\le .568\,x/L &&(2\le u\le3),\label{eq:orientation-base-568}\\
 \Phi(z^3,z-)&\le .5656\,z^3/L,\label{eq:orientation-base-endpoint}\\
 \Phi(x,z-)&\le .5663\,x/L &&(3\le u\le9).
 \label{eq:orientation-middle-5663}
\end{align}
Every terminating decimal in this section is an exact rational constant.
\end{proposition}

\begin{proof}
Put $A=2.53816$, $\beta=2.3\cdot10^{-8}$, and $B=1+\beta$.
We use the following explicit prime estimates:
\begin{align*}
 \frac t{\log t}\left(1+\frac1{\log t}+\frac2{\log^2t}\right)
 &\le\pi(t)\le
 \frac t{\log t}\left(1+\frac1{\log t}+\frac A{\log^2t}\right),\\
 t\left(1-\frac{.2}{\log^2t}\right)&\le\vartheta(t)\le Bt
 \qquad(t\ge10^8).
\end{align*}
The prime-counting estimates are Corollary~5.2 of Dusart
\cite{rough-Dusart2018}; their validity is independently discussed
in Fan \cite[p.~125, footnote~2]{rough-Fan2024}.
The upper Chebyshev estimate is
\eqref{eq:proof-sharp-theta-upper}, derived from
Lichtman--Pomerance~\cite[Proposition~2.1]{rough-LichtmanPomerance2018} and the stated finite small-prime checks.
The lower one is
Dusart's Theorem~5.2 \cite{rough-Dusart2010}, with a corrected
independent proof in \cite[Corollary~11.2]{broadbent2021}.

First suppose $2\le u\le3$. Set $s=\pi(\sqrt x)$ and $r=\pi(z-)$.
Counting rough primes and semiprimes gives
\begin{equation}
 \Phi(x,z-)\le\pi(x)-\frac{s^2}2+\frac s2
 +\frac{r^2}2-\frac{3r}2+2
 +\sum_{z\le q\le\sqrt x}\pi(x/q).
 \label{eq:orientation-exact-base}
\end{equation}
The constant $2$ includes the integer $1$ and the possible cube $z^3$
when $z$ is prime. For $k=1,2,3$, the function
\[
 f_k(t)=\frac1{t\log t\,\log^k(x/t)}
\]
is decreasing on $[z,\sqrt x]$, because
$t f_k'(t)/f_k(t)=-1-1/\log t+k/\log(x/t)<0$.
Consequently, partial summation and
$\vartheta(z-)\ge z(1-.2/L^2)-L$ give
\[
 \sum_{z\le q\le\sqrt x}\frac1{q\log^k(x/q)}
 \le B\int_z^{\sqrt x}\frac{dt}{t\log t\,\log^k(x/t)}
       +\frac d{L\{L(u-1)\}^k},\qquad
 d=\beta+\frac{.2}{L^2}+Le^{-L}.
\]
Define
\begin{align*}
 I_1(u)&=\frac{\log(u-1)}u,\\
 I_2(u)&=\frac{\log(u-1)+1-(u-1)^{-1}}{u^2},\\
 I_3(u)&=\frac{\log(u-1)+4-u/(u-1)-u^2/[2(u-1)^2]}{u^3}.
\end{align*}
The displayed integral, multiplied by $L$, equals $I_k(u)/L^{k-1}$.
Dropping $-3r/2$ in \eqref{eq:orientation-exact-base} and substituting
the prime estimates therefore yields
\begin{align}
 \frac{L\Phi(x,z-)}x\le{}&
 \frac1u\left(1+\frac1{uL}+\frac A{u^2L^2}\right)
 -\frac2{u^2L}\left(1+\frac2{uL}+\frac8{u^2L^2}\right)^2\notag\\
 &+\frac{e^{-uL/2}}u\left(1+\frac2{uL}+\frac{4A}{u^2L^2}\right)
 +\frac{e^{-(u-2)L}}{2L}\left(1+\frac1L+\frac A{L^2}\right)^2
 +2Le^{-uL}\notag\\
 &+B\left(I_1+\frac{I_2}L+\frac{AI_3}{L^2}\right)
 +d\left(\frac1{L(u-1)}+\frac1{L^2(u-1)^2}
                  +\frac A{L^3(u-1)^3}\right).
 \label{eq:orientation-base-formula}
\end{align}

Here is a short verification uniform over the unbounded range of $L$.
Let $W=5/92$, so $1/L<W$, and set
\[
 c_1(u)=\frac{-1+B\{\log(u-1)+1-(u-1)^{-1}\}}{u^2}.
\]
After expanding the negative square in
\eqref{eq:orientation-base-formula}, the coefficient of $L^{-1}$ is
$c_1(u)$. The coefficient of $L^{-2}$ is negative: its numerator is
\[
 A-8+BA\left\{\log(u-1)+4-\frac u{u-1}
                         -\frac{u^2}{2(u-1)^2}\right\},
\]
which is increasing on $[2,3]$ and, at $u=3$, equals
$A-8+BA(\log2+11/8)<0$. All remaining coefficients arising from that
square are negative. Also,
\[
 d<.000591,\qquad
 \frac W2(1+W+AW^2)^2<.03064.
\]
The $d$ term is at most $.000591W(1+W+AW^2)$;
the additional term $\beta I_1$ is at most $\beta\log2/2$;
and the positive square-root and constant terms total less than
$6\cdot10^{-9}$. Together these are less than $.000035$. Thus
\begin{equation}
 \frac{L\Phi(x,z-)}x\le
 \omega(u)+W\max\{c_1(u),0\}+.000035
             +.03064e^{-18.4(u-2)},
 \label{eq:orientation-base-envelope}
\end{equation}
where $\omega(u)=(1+\log(u-1))/u$ on $[2,3]$.
The function $c_1$ is increasing, as its derivative has positive
numerator
\[
 2+B\left\{-1+\frac4{u-1}+\frac1{(u-1)^2}-2\log(u-1)\right\}.
\]
The four rows below bound the three variable terms on the right of
\eqref{eq:orientation-base-envelope}; each row gives a total below
$.568$ after adding $.000035$.
\[
\begin{array}{c|c|c|c}
 u&\omega(u)&\max\{c_1(u),0\}&e^{-18.4(u-2)}\\\hline
 {[2,2.1]}&1.096/2.1&0&1\\
 {[2.1,2.5]}&.562187&0&.159\\
 {[2.5,2.9]}&.567144&.013739&.000102\\
 {[2.9,3]}&.566157&.021461&.000102
\end{array}
\]
For the global bound on $\omega$, its maximum $w$ satisfies
$we^w=1$, whereas $.567144e^{.567144}>1$.
At $u=3$ itself, using $\log2<.693148$ and
$e^{-18.4}<1.021\cdot10^{-8}$ in
\eqref{eq:orientation-base-envelope} gives a value below $.5656$.
This proves \eqref{eq:orientation-base-568} and
\eqref{eq:orientation-base-endpoint}.
All elementary numerical inequalities just used are verified by
rational Taylor series in the accompanying program
\path{semiprime_middle_constants.py}; no floating-point sign
is used in that verification.

For the bootstrap, the same partial summation gives, for
$10^8\le a\le b$,
\[
 \sum_{a\le q<b}\frac1{q\log q}
 \le B\left(\frac1{\log a}-\frac1{\log b}\right)
       +\frac{\delta(a)}{\log a},\qquad
 \delta(a)=\frac\beta{\log a}+\frac{.2}{\log^3a}+\frac1a
 <\delta_0:=.0000322.
\]
Put $c=.568$, $b_0=.5656$, and $h=.5663$.
We use the half-open version of Buchstab's identity~\cite{buchstab1937,rough-Fan2024},
\[
 \Phi(x,a-)=\Phi(x,b-)+\sum_{a\le q<b}\Phi(x/q,q-)
 \qquad(a\le b).
\]
Thus the cutoff prime, when present, belongs to the first term and is
not counted again in the sum. For $3\le u\le4$, take $b=x^{1/3}$.
Every inner ratio lies in $[2,3]$, so
\[
 \frac{L\Phi(x,z-)}x
 \le\frac{3b_0}u+Bc\left(1-\frac3u\right)+c\delta_0
 \le\frac{3b_0+c}4+c(\beta+\delta_0)<h.
\]
For $4\le u\le9$, split the Buchstab sum at $x^{1/4}$ and
$x^{1/3}$. Assuming the $h$ bound for inner ratios from $3$ to
$u-1$, the lower part uses $h$ and the upper part uses $c$. Therefore
\begin{align*}
 \frac{L\Phi(x,z-)}x
 &\le\frac{3b_0}u+Bh\left(1-\frac4u\right)
       +\frac{Bc}u+h\delta_0+\frac{4c}u\delta_0\\
 &\le h+\frac{3b_0+c-4h}u+(h+c)(\beta+\delta_0)\\
 &\le h-\frac{.0004}9+(h+c)(\beta+\delta_0)<h.
\end{align*}
Induction on the unit intervals $[4,5],\ldots,[8,9]$ proves
\eqref{eq:orientation-middle-5663}.
\end{proof}

\subsection{Comparison with the orientation budget}
Assume now that $z=p\ge10^8$ is prime, put $y=x$ in the preceding
bounds, and let $C=11/10$. For every $u=\log y/\log p\ge2$, the
Rosser--Schoenfeld estimates~\cite[(3.25), (3.26)]{rough-RS1962} give
\[
 L\alpha_p\ge a_0:=.5614\left(1-\frac1{2(18.4)^2}\right),
 \qquad L\alpha_p<.564,\qquad
 \alpha_q\ge\frac{.56}{\log q}\quad(q\ge p).
\]
Combining $\pi(y)>y/\log y$, $\pi(p)<1.256p/L$, and
$\vartheta(p-)<1.017p$ yields
\begin{align*}
 \frac Ly\left\{\frac L C\sum_{p<q\le y}\alpha_q
       -\frac{\alpha_p}C\vartheta(p-)\right\}
 &\ge \frac{.56}{Cu^2}
 -\left(\frac{.56\cdot1.256}{Cu}
                +\frac{.564\cdot1.017}C\right)\frac py\\
 &>\frac{G}{u^2},\qquad G:=\frac{.56}C-.0001.
\end{align*}
Indeed, the coefficient of $p/y$ is below $1$, and
$u^2p^{1-u}\le4/p\le4\cdot10^{-8}<.0001$.
The two exact rational comparisons
\[
 .568<a_0+\frac G9,\qquad
 .5663<a_0+\frac G{81}
\]
now prove
\[
 \Phi(y,p-)-y\alpha_p
 \le1+\frac L C\sum_{p<q\le y}\alpha_q
             -\frac{\alpha_p}C\vartheta(p-)
\]
throughout $2\le u\le9$: use the first comparison for $2\le u\le3$
and the second for $3\le u\le9$. The positive constant $1$ is not
needed in these ranges.

\subsection{The large-\texorpdfstring{$u$}{u} range of the explicit orientation}
\label{sec:semiprime-large-u}
Write
\[
 \alpha_p=\prod_{q<p}(1-1/q),\qquad L=\log p,\qquad
 u=\frac{\log y}{L},\qquad C=\frac{11}{10}.
\]
In this subsection assume $p\ge10^8$ and $u\ge9$. We prove the
orientation inequality
\begin{equation}
 \Phi(y,p-)-y\alpha_p
 \le 1+\frac{L}{C}\sum_{p<q\le y}\alpha_q
             -\frac{\alpha_p}{C}\vartheta(p-).
 \label{eq:semiprime-large-u-target}
\end{equation}
The letters $p,q$ denote primes. All decimal constants in this proof
are terminating rationals.

The Rosser--Schoenfeld product bounds~\cite[(3.25), (3.26)]{rough-RS1962} give, in this range,
\[
 \alpha_q\ge\frac{0.56}{\log q}\quad(q\ge p),\qquad
 L\alpha_p<0.564.
\]
Use also $\pi(y)>y/\log y$, $\pi(p)<1.256p/L$, and
$\vartheta(p-)<1.017p$. Consequently
\begin{align*}
 \frac{L}{y}\left[
  \frac L C\sum_{p<q\le y}\alpha_q
       -\frac{\alpha_p}{C}\vartheta(p-)\right]
 &\ge \frac{0.56}{C u^2}
   -\left(\frac{0.56\cdot1.256}{C u}
                    +\frac{0.564\cdot1.017}{C}\right)\frac p y\\
 &>\frac{0.56/C-0.0001}{u^2}.
 \tag{G1}
\end{align*}
For the last estimate it is enough to use $u\ge2$, $p\ge10^8$,
and the fact that $u^2p^{1-u}$ decreases in both variables on this
range. Its maximum is $4\cdot10^{-8}$, and the displayed coefficient
is less than one.

For the rough count apply the pre-sieved Selberg estimate
\eqref{eq:proof-selberg-30}, proved in
Appendix~\ref{sec:self-contained-selberg}, with initial modulus $30$,
using
\[
 z=23/20,\qquad \epsilon=z/L,\qquad
 D=\frac{y}{5u^2L^3}.
\]
It yields
\[
 \frac{\Phi(y,p-)}y
 \le\frac{\alpha_p}{1-f}+\frac1{25u^2L},\qquad
 f=D^{-\epsilon}\prod_{7\le q<p}
                  \left(1+\frac{q^{2\epsilon}-1}{q}\right).
\]
These parameters satisfy $1<D<4y/15$: the lower bound follows from
$\log D=uL-\log5-2\log u-3\log L>150$ at the lower corner
$(u,L)=(9,18.4)$ and its increase in each variable; the upper bound
is immediate from $5u^2L^3>15/4$.

For completeness, the prime-sum estimate needed here has a short
derivation. Put $a=2z/L<1/8$ and
$I(v)=\int_0^v(e^t-1)t^{-1}\,dt$. The function
\[
 w(t)=\frac{t^a-1}{t\log t}=\int_0^a t^{s-1}\,ds
\]
decreases for $t\ge2$. Partial summation with
$\vartheta(t)<1.017t$ therefore gives
\[
 \sum_{q<p}\frac{q^a-1}{q}
 \le1.017\left[I(2z)-I(a\log2)
                  +\frac{e^{a\log2}-1}{\log2}\right].
\]
The terms after $I(2z)$ are harmless after removing the primes
$2,3,5$. Indeed, $I(a\log2)\ge a\log2$, while
$(e^{a\log2}-1)/\log2\le a2^a<1.1a$.
The bounds $\log2>.69$ and $\log3>1.09$ show that this correction,
including its factor $1.017$, is less than $.417a$, whereas the
removed $2$- and $3$-terms alone exceed
$a(\log2/2+\log3/3)>.708a$.
Using $\log(1+t)\le t$ in the product defining $f$ now proves
\[
 \log f\le -zu+\frac zL(\log5+2\log u+3\log L)+1.017I(2.3).
 \tag{G2}
\]
Here $L>18.4$, $I(2.3)<4.745$, and the right side decreases with
$L\ge18.4$. At $u=9$, the elementary bounds
$\log5<1.610$, $\log9<2.198$, and $\log18.4<2.913$ give
\[
 \log f< -\frac{23}{20}\,9
  +\frac{23}{368}(1.610+2\cdot2.198+3\cdot2.913)
  +1.017\cdot4.745
 =-4.6027725<-\log99.
\]
The upper bound on $u^2f$ decreases for $u\ge9$: its logarithmic
derivative is at most $2.125/u-1.15<0$. The same is true of $f$.
Thus
\[
 u^2\frac f{1-f}<\frac{81}{98}\qquad(u\ge9).
\]
It follows that
\begin{align*}
 \frac{L}{y}\bigl(\Phi(y,p-)-y\alpha_p\bigr)
 &<\frac1{u^2}\left(0.564\frac{81}{98}+\frac1{25}\right)\\
 &<\frac{0.56/(11/10)-0.0001}{u^2}.
 \tag{G3}
\end{align*}
The last strict comparison is rational; its margin is
$15241/5390000>0$. Combining (G1) and (G3) proves
\eqref{eq:semiprime-large-u-target}, even without using its positive
constant $1$.

The independent arithmetic file
\path{root/semiprime_large_u_constants.py}
checks the displayed logarithmic, exponential, and rational comparisons
with outward rational bounds.

\section{Exact finite-parameter certificates for the semiprime orientation}
\label{sec:semiprime-finite}

Put $C=11/10$, $\alpha_p=\prod_{q<p}(1-1/q)$, and
$\vartheta(t)=\sum_{q\le t}\log q$.  The orientation condition to be
verified, for a prime $p$ and $y\ge p$, is
\begin{equation}\label{eq:finite-orientation-target}
 \Phi(y,p-)-y\alpha_p
 \le 1+\frac{\log p}{C}\sum_{p<q\le y}\alpha_q
          -\frac{\alpha_p\vartheta(p-)}{C}.
\end{equation}
All sums indexed by $p,q$ in this section are over primes.  The source
Euler products and logarithms are bounded outward; no floating-point
comparison is used to establish a certificate.

\subsection{A complete base through \texorpdfstring{$10^8$}{100,000,000}}

The program \path{semiprime_alpha_exact.cpp} verifies
\eqref{eq:finite-orientation-target} whenever $p y\le10^8$, $y\ge p$,
and $y$ is an integer.  For fixed $p$, the rough count and the weighted
prime sum are constant between consecutive integers, while the slack in
\eqref{eq:finite-orientation-target} increases linearly with $y$.
Consequently the integer checks cover all real $y$ in the same region.

The directed scale is $D=10^{14}$.  If $a_p^-,a_p^+$ enclose $D\alpha_p$,
their updates at a prime are the floor and ceiling of multiplication by
$(p-1)/p$.  Let $s^-(t)=\sum_{q\le t}a_q^-$; differences of these prefix
sums are sums of lower bounds, rather than differences of unrelated
interval estimates.  Logarithms are enclosed using
\[
 \log z=2\sum_{j=0}^{39}\frac{w^{2j+1}}{2j+1}
       +\mathcal R,\qquad w=\frac{z-1}{z+1},\quad 1\le z\le2.
\]
Every multiplication and division is rounded in its indicated direction.
The omitted positive tail is less than $D^{-1}$.  Powers of two reduce
arbitrary integer arguments to this interval.

The tested integer inequality is
\[
 11D\{D(1-\Phi(y,p-))+y a_p^-\}
 +10\ell_p^-\{s^-(y)-s^-(p)\}
 -10a_p^+\vartheta_p^+\ge0,
\]
where $\ell_p^-\le D\log p$ and
$\vartheta_p^+\ge D\vartheta(p-)$.  All intermediates fit signed
128-bit integers at the stated cutoff.  The complete run made
$242{,}570{,}204$ comparisons.  Its smallest displayed slack was
$0.042134\ldots$, at $(p,y)=(7,7)$; the decision itself uses the integer
numerator, not this display value.

For graph vertices $p>\sqrt{x}$, the orientation load is
$\alpha_p\vartheta(\lfloor x/p\rfloor)/C\le x\alpha_p/p$ by the global
bound $\vartheta(t)<1.017t<Ct$.  Thus the base certificate also establishes
the whole semiprime orientation graph for every $x\le10^8$.

\subsection{Finite prime blocks and an unbounded arithmetic range}

The remaining finite-prime computation uses $3{,}041$ consecutive blocks
of primes from $7$ through $99{,}999{,}989$.  A block has endpoints
$p_0\le p_1$. We write $a_-$ for a lower bound on
$\alpha_{p_1}$ and $a_+$ for an upper bound on $\alpha_{p_0}$.
For every prime $p$ in the block and every integer $y\in[A,B]$, the right
side of \eqref{eq:finite-orientation-target}, after division by $y$, is
at least
\begin{equation}\label{eq:block-orientation-target}
 T(A,B)=\frac{L_0}{C}\,b(B)
       \left(\frac1{\log B-1}-\frac{\pi(p_1)}A\right)
       -\frac{1.017a_+p_1}{CA}+\frac1B,
\end{equation}
where $L_0\le\log p_0$ and
\[
 b(B)=\frac{0.5614}{\log B}
             \left(1-\frac1{2\log^2 B}\right)
       \le\prod_{q\le y}(1-1/q).
\]
In the actual checker, each occurrence of $\log B$ is replaced by
the interval endpoint appropriate to its sign and monotonicity.  The parenthesis in
\eqref{eq:block-orientation-target} is checked to be nonnegative.
The inequality follows from $\pi(y)\ge y/(\log y-1)$, valid here because
$y\ge5394$, and from retaining only transferred primes $q>p_1$.
It also uses $\vartheta(p-)\le1.017p_1$.

The checker usually compares $T(A,B)$ with upper bounds on
$\Phi(y,p_0-)/y-a_-$, which dominate
$\Phi(y,p-)/y-\alpha_p$.  One point-block exception uses exact
inclusion--exclusion cancellation, as specified below.  Three general
families of rough-number bounds are used.  First, pre-sieving by $2,3,5$
and applying even Bonferroni
truncation gives
\[
 \Phi(y,p_0-)\le
 \frac4{15}\left(\sum_{j=0}^k(-1)^j e_j\right)y
 +\frac{14}{15}\sum_{j=0}^k\binom mj,
 \qquad k\ \text{even},
\]
where $m=\pi(p_0)-4$ and $e_j$ is the elementary symmetric sum of degree
$j$ in $\{1/q:7\le q<p_0\}$.  The discrepancy of the count of integers
coprime to $30$ is at most $14/15$.  Second, the exact factor-count
certificate in Subsection~\ref{sec:finite-six-replacement} proves
$\Phi(y,p_0-)\le0.6y/\log p_0$ on all $251$ stored intervals that
use this bound. These are point blocks with $107\le p_0=p_1\le997$
and $B<p_0^4$.
Third, the directly certified base constant $0.57163$ from
Appendix~\ref{sec:proof-certified-rough-base} on the initial Buchstab
range is iterated with the directed relative loss
\[
 \delta=\max\left\{\frac{1.95}{\lfloor\sqrt{p_0}\rfloor L_0},10^{-4}\right\}
 \quad(p_0\ge1000).
\]
For a point block $p_0=p_1=p<241$, complete inclusion--exclusion can
also be used.  Its main term is the \emph{exact} $y\alpha_p$, so
\[
 \frac{\Phi(y,p-)}y-\alpha_p
 \le \frac{\lceil(14/15)2^m\rceil}{y}.
\]
This option cancels the true product directly and does not replace it
by the rounded lower endpoint $a_-$.  The point-block guard is therefore
essential.  It is used in one accepted interval, namely $p=11$ and
$9{,}090{,}910\le y\le45{,}949{,}729{,}863{,}572{,}160$.

The following lemma supplies the full iteration statement used by the
finite verifier, including uniformity over every prime encountered in
later Buchstab steps (compare \cite[\S6, (20)--(23)]{rough-FanPomerance2023}).

\paragraph{Uniform rough-number lemma.}
Let $p_0\ge1000$ be prime and set
\[
 d_0=\max\left\{\frac{1.95}{\sqrt{p_0}\log p_0},10^{-4}\right\}.
\]
For each integer $k\ge3$, every real threshold $a\ge p_0$, and
$2\le\log X/\log a<k$, one has
\begin{equation}\label{eq:uniform-finite-bootstrap}
 \Phi(X,a-)\le0.57163(1+d_0)^{k-3}\frac{X}{\log a}.
\end{equation}
The statement with $d_0$ replaced by the larger directed value $\delta$
above is therefore valid as well.

To prove the lemma, use the base estimate
$\Phi(X,a-)\le0.57163X/\log a$ for real $a\ge1000$ and
$a^2\le X<a^3$, proved directly in
Lemma~\ref{lem:proof-certified-rough-base} for real thresholds, including
the endpoint $X=a^3$.
Partial summation, with its error verified below, gives for primes
$a\le b\le a^{4/3}$,
\begin{equation}\label{eq:prime-reciprocal-bootstrap}
 \sum_{a\le r\le b}\frac1{r\log r}
 \le\frac1{\log a}-\frac1{\log b}+\frac{d_0}{\log a}
 \qquad(a\ge p_0).
\end{equation}
Here is a uniform verification of its error term, with the initial
endpoint range handled explicitly.  For every prime
$1000\le a\le1433$, the program
\path{semiprime_bootstrap_endpoint_repair.py} directly verifies
\[
 \sum_{a\le r\le b}\frac1{r\log r}
       +\frac1{\log b}-\frac1{\log a}
 \le\frac{1.95}{\lceil\sqrt a\rceil\log^2a}
 \le\frac{1.95}{\sqrt a\log^2a}
\]
for all primes $b$ with $a\le b$ and $b^3\le a^4$.
There are $59$ starting primes and $78{,}867$ endpoint pairs.
The checker uses its own outward integer logarithm enclosures at
scale $10^{40}$ and an $80$-term series; the independent interval
replay repeats these inequalities using a different logarithm helper.
The smallest certified margin exceeds $0.000327266$, at
$(a,b)=(1423,1627)$.  This finite check avoids extending a
left-limit Chebyshev estimate beyond its published domain.

If $1433<a\le10^{14}$, then $b\le a^{4/3}<10^{19}$.
Lichtman--Pomerance \cite[Proposition~2.1]{rough-LichtmanPomerance2018}
give
\[
 0.05\sqrt t\le t-\vartheta(t)\le1.95\sqrt t
       \qquad(1427\le t\le10^{19}).
\]
Taking a left limit at $a>1433$ gives
$a-\vartheta(a-)\le1.95\sqrt a$, while
$\vartheta(t)\le t$ throughout $[a,b]$.
Applying partial summation to
$1/(t\log^2t)$ bounds the excess in
\eqref{eq:prime-reciprocal-bootstrap} by
$1.95/(\sqrt a\log^2a)$, at most $d_0/\log a$.
If $a>10^{14}$, the corrected explicit estimate
$|\vartheta(t)-t|\le0.2t/\log^2t$
\cite[Corollary~11.2]{broadbent2021}, valid for $t\ge3594641$,
instead bounds the excess by
\[
 \frac{0.2}{3\log^3a}+\frac{0.5}{\log^4a}
                   +\frac1{a\log a}.
\]
The last term allows the omitted endpoint prime.  Since $\log a>32$,
the corresponding relative error is less than
$0.2/(3\cdot32^2)+0.5/32^3+10^{-14}<10^{-4}$.

Finally use Buchstab's identity~\cite[(20)]{rough-FanPomerance2023} at $z=X^{1/k}$:
\[
 \Phi(X,a-)=\Phi(X,z)+
       \sum_{a\le r\le z}\Phi(X/r,r-).
\]
If $k\le\log X/\log a<k+1$, all inner arguments have ratio in
$[2,k)$.  The threshold term follows by applying the induction
hypothesis to $z+\varepsilon$ and taking a right limit at ratio $k$.
Let $q_0$ be the first prime at least $a$.  If $q_0>z$, the sum is
empty and $1/\log z\le1/\log a$.  Otherwise, let $b$ be its last
prime.  Then $b\le z\le a^{1+1/k}\le q_0^{4/3}$, and
\eqref{eq:prime-reciprocal-bootstrap} gives
\[
 \frac1{\log z}+\sum_{a\le r\le z}\frac1{r\log r}
 \le\frac{1+d_0}{\log q_0}\le\frac{1+d_0}{\log a}.
\]
This incurs a factor at most $1+d_0$ and proves the induction without
any assertion about gaps between primes.
For each interval upper endpoint $B$, the finite verifier uses the
least integer $k\ge3$ with $B<p_0^k$.

The generated records cover, without gaps, every integer interval
\[
 \max\left\{p_0^2,5394,
          \left\lceil\frac{100000001}{p_1}\right\rceil\right\}
 \le y\le p_1^{16}-1.
\]
There are $14{,}458$ accepted intervals.  They cover every case with
$7\le p<10^8$, $y\ge p^2$, $py>10^8$, and $y<p^{16}$.

\subsection{The tails for primes below 241}

For a prime $p<241$, let $i=\pi(p-)$.  Complete inclusion--exclusion gives
\[
 \Phi(y,p-)-y\alpha_p\le2^i.
\]
Discarding all transferred primes $q\le241$ and using
$\alpha_q\log q>0.55$ for $q>241$ gives
\[
 \frac{\log p}{C}\sum_{p<q\le y}\alpha_q
 \ge \frac{\log p}{2}
       \left\{\frac{y}{\log^2 y}-\frac{53}{\log y}\right\}.
\]
The expression in braces increases for $y>e^2$.  Moreover
$\alpha_p\vartheta(p-)/C\le1.017p/C$.  The program
\path{semiprime_small_tails.py} checks with rational log enclosures
that
\[
 1-2^i+\frac{\log p}{2}
       \left\{\frac{Y}{\log^2 Y}-\frac{53}{\log Y}\right\}
       -\frac{1.017p}{C}>0.
\]
Here $Y=p^{16}$ for $p\ge7$, and
$Y=\lceil100000001/p\rceil$ for $p=2,3,5$.  All $52$ checks pass and
therefore establish all corresponding infinite tails. For $p=2,3,5$,
the integer tail starts immediately after the last integer covered by
the complete finite base. For $7\le p<241$, it starts at $p^{16}$,
immediately after the required block range $y<p^{16}$. Thus these
interfaces leave no integer uncovered.

\subsection{Independent reconstruction and scope}

The snapshot scale is $10^{30}$.  The independent Python replay
reconstructs all $5{,}761{,}455$ primes up to $10^8$, all $4{,}856$
directed product and symmetric-sum snapshots, every block endpoint, all
$14{,}458$ interval inequalities, and the $52$ small-prime tails.
It does not import the producer's interval-acceptance function.  The
remaining analytic regions are the low-$u$ estimate for $p\ge241$,
the tail for $p\ge241$ and $u\ge15$, the middle range
$p\ge10^8$, $2\le u\le9$, and the sharper tail for
$p\ge10^8$, $u\ge9$. Together these regions establish the universal
orientation inequality; the finite certificate alone is not a
substitute for those analytic arguments.

\subsection{A finite replacement for the remaining 0.6 bounds}
\label{sec:finite-six-replacement}

The parameter certificate above contains $251$ intervals labelled
\texttt{global\_0.6}.  The label is retained for reproducibility, but no
published rough-number bound is needed to validate these intervals.
Every one is a point-prime interval: $107\le p\le997$ is fixed and
$p^2\le A\le B<p^4$.  The largest right endpoint is
$8\,573\,886\,145$.

\begin{lemma}[Exact finite rough-number bounds]
\label{lem:finite-six-replacement}
For every one of these $251$ stored intervals and every real $y$ in that
interval,
\[
  \Phi(y,p-)\le\frac{3y}{5\log p}.
\]
The assertion is certified by $21\,232$ integer subintervals, using only
exact prime, semiprime, and three-prime-factor counts and the explicit
upper bound for $\pi$ stated among the prime inputs.
\end{lemma}

\begin{proof}
For integer $B<p^4$, unique factorization gives the exact identity
\[
 \Phi(B,p-)=1+\pi(B)-\pi(p-)+S_2(B,p)+S_3(B,p),
\]
where
\begin{align*}
 S_2(B,p)
 &=\sum_{\substack{q\ge p\\q^2\le B}}
       \bigl(\pi(B/q)-\pi(q)+1\bigr),\\
 S_3(B,p)
 &=\sum_{\substack{q\ge p\\q^3\le B}}
       \ \sum_{\substack{r\ge q\\qr^2\le B}}
       \bigl(\pi(B/(qr))-\pi(r)+1\bigr).
\end{align*}
All summation variables are prime.  The factors are ordered increasingly,
so each integer with two or three prime factors, including repetitions,
is counted once.  Four factors are impossible because $B<p^4$.
All counts in the sums use arguments at most $B/p$.  The sieve limit
required over all stored intervals is only
\[
 M=\max\lfloor B/p\rfloor=8\,599\,685.
\]
In particular the prime summation ranges are also contained in this
table, since $p\le\sqrt B$ implies $\sqrt B\le B/p$.

For each original interval, start at its integer left endpoint $a$ and
take $b=\min(B,\lfloor105a/100\rfloor)$; continue at $b+1$.
For every resulting cell $[a,b]$, the checker proves
\begin{equation}\label{eq:finite-six-cell}
 \frac{(\log p)_+}{a}
 \left\{1-\pi(p-)+S_2(b,p)+S_3(b,p)
   +\frac b{(\log b)_-}
      \left(1+\frac1{(\log b)_-}
                  +\frac{2.53816}{(\log b)_-^2}\right)\right\}
 <\frac35.
\end{equation}
Subscripts denote directed logarithm enclosures.  The prime-count upper
bound makes the braces an upper bound for $\Phi(b,p-)$; they are positive.
For integer $a\le y\le b$, monotonicity gives
$\Phi(y,p-)\le\Phi(b,p-)$ and $y\ge a$, so
\eqref{eq:finite-six-cell} proves the claim.  For real $y$, apply the same
argument to $\lfloor y\rfloor$ and use $y\ge\lfloor y\rfloor$.

The C++ producer builds the prime table and counts both sums with integers.
The Python acceptance checker uses scale $10^{30}$ and directed logarithm
bounds, clearing positive denominators in every comparison.  A separate
Python replay rebuilds the prime table, recomputes both sums using explicit
prime values rather than the producer's prime indices, and repeats every
comparison with independent $50$-term logarithm enclosures.  Both verify all
$251$ original ranges and all $21\,232$ cells without gaps or extra cells.
The largest normalized upper bound occurs for
\[
 p=967,\qquad [a,b]=[538\,798\,292,565\,738\,206],
\]
and is less than $3/5-0.0076$ in both implementations.  The full table
contains $577\,424$ primes.  The source files are
\path{global_rough_counts.cpp},
\path{semiprime_global_rough_certificate.py}, and
\path{semiprime_global_rough_replay.py}; the retained count table
records every cell and both integer factor counts.
\end{proof}

Consequently, for each use of the stored label \texttt{global\_0.6}, the
coefficient $3/(5L_0)-a_-$ used by the original interval
checker follows from Lemma~\ref{lem:finite-six-replacement}.  The original
interval records and their acceptance margins remain unchanged.

\section{Coverage of all parameters and completion of the proof}
\label{sec:semiprime-completion}

We now collect the estimates, including all interfaces between their
ranges. Put $T=10^8$. To verify
\eqref{eq:semiprime-master-inequality}, it is enough to consider a prime
$p$ and an integer $y\ge p$, because between successive integers the
rough count and prime sum are constant and the slack increases.
Write $u=\log y/\log p$.

\begin{longtable}{@{}p{0.53\textwidth}p{0.42\textwidth}@{}}
\toprule
Parameters & Verification\\
\midrule
\endhead
$py\le T$, every prime $p$ &
Directed base certificate, independently replayed.\\[4pt]
$p\ge241$, $1\le u\le2$ &
The low-$u$ estimate, Section~\ref{sec:semiprime-low-u}.\\[4pt]
$7\le p<T$, $2\le u<16$, $py>T$ &
The finite blocks, Section~\ref{sec:semiprime-finite}.\\[4pt]
$7\le p<241$, $u\ge16$ &
The inclusion--exclusion tail checks starting at $p^{16}$.\\[4pt]
$p=2,3,5$, $py>T$ &
The same tail checks starting at
$\lceil(T+1)/p\rceil$.\\[4pt]
$p\ge241$, $u\ge15$ &
The analytic tail, Section~\ref{sec:semiprime-tail-241}.\\[4pt]
$p\ge T$, $2\le u\le9$ &
The refined middle estimates,
Section~\ref{sec:semiprime-middle-large}.\\[4pt]
$p\ge T$, $u\ge9$ &
The sharper Selberg tail,
Section~\ref{sec:semiprime-large-u}.\\
\bottomrule
\end{longtable}

Here is an explicit check that the table leaves no case uncovered.
If $py\le T$, the base applies. Otherwise $p=2,3,5$ is covered by
its stated tail. If $7\le p<241$ and $y<p^2$, then
$py<p^3<241^3<T$, a contradiction. Thus the remaining small primes
have $y\ge p^2$ and are covered by the finite blocks when $y<p^{16}$,
and by their elementary tails when $y\ge p^{16}$.

Suppose next that $241\le p<T$. The low-$u$ proof covers $y\le p^2$.
For $y>p^2$, the finite blocks cover $y<p^{16}$; the analytic tail
covers $y\ge p^{16}$, since its hypothesis is only $u\ge15$.
Finally, if $p\ge T$, the low-$u$ proof covers $1\le u\le2$,
the middle proof covers $2\le u\le9$, and the sharper tail covers
$u\ge9$.

For the finite-block invocation, a prime $p$ lies in a unique
consecutive block $[p_0,p_1]$. The integer condition $py>T$ implies
\[
 y\ge\left\lceil\frac{T+1}{p}\right\rceil
   \ge\left\lceil\frac{T+1}{p_1}\right\rceil,
\]
while $y\ge p^2\ge p_0^2$ and $y<p^{16}\le p_1^{16}$.
The additional lower endpoint $5394$ loses no case: if $y<5394$
and $y\ge p^2$, then $py\le y^{3/2}<5394^{3/2}<T$.
Thus every required integer belongs to one of the verified intervals.
Their exact adjacency and the consecutiveness of the prime blocks
are checked in the independent replay.

\begin{proof}[Proof of Theorem~\ref{thm:arratia-one-prime}]
The preceding coverage establishes
\eqref{eq:semiprime-master-inequality} for every prime $p$ and every
real $y\ge p$. Therefore the orientation in
Section~\ref{sec:semiprime-explicit-orientation} obeys every vertex
capacity for every real $x\ge1$: vertices $p\le\sqrt x$ are covered by
that inequality, and vertices $p>\sqrt x$ by the global Chebyshev bound.
The semiprime reduction, Theorem~\ref{thm:semiprime-reduction}, gives
every core Hall inequality at every cutoff $n$. Proposition
\ref{prop:semiprime-exact-hall} then constructs the required coupling,
with the full independent geometric source marginal. This proves
the assertion. The case $n=1$ is also immediate from $N=M=P=1$.
\end{proof}

The conclusion is an existence theorem for every positive integer $n$.
The integer transport construction in the Hall proof makes the
existence effective for any specified finite cutoff. Section
\ref{sec:semiprime-prefix-source} gives a smaller source with only
$n$ states, and Section~\ref{sec:semiprime-deletion-kernel} proves
a stronger assertion with an explicit randomized deletion rule.
Section~\ref{sec:semiprime-linear-network} then gives a direct
prefix-tree coupling and a rational construction with a linear number
of vertices and arcs.

\section{A finite source and an explicit coupling procedure}
\label{sec:semiprime-prefix-source}

The first-entry proof yields a finite source that is smaller than the
original geometric source.  This gives a concrete finite transportation
problem at every cutoff, followed by an explicit restoration of the
independent geometric coordinates.

Let
\[
 M_n=\prod_{p\le n}p^{Z_p},\qquad
 \mathbb P(Z_p=k)=(1-1/p)p^{-k}\quad(k\ge0),
\]
with independent coordinates. Write the prime factors of $M_n$ in
nondecreasing order, counting multiplicity. Define $J_n$ to be the product
of the longest initial segment whose product is at most $n$; the empty
segment has product $1$. In particular, if $M_n\le n$, then $J_n=M_n$.
Always $1\le J_n\le n$ and $J_n\mid M_n$.

For $j\in[n]$, put $P^+(1)=1$ and define
\[
 A_n(j)=\{q\le n:q\text{ prime},\ q<P^+(j)
                              \text{ or }q\le n/j\},
 \qquad
 \sigma_n(j)=\frac1j\prod_{q\in A_n(j)}\left(1-\frac1q\right).
\]

\begin{proposition}[Exact finite source law]
For every $j\in[n]$, one has $\mathbb P(J_n=j)=\sigma_n(j)$.
Conditional on $J_n=j$, the coordinates of $M_n$ are independent and
can be sampled as follows:
\[
 Z_q=\begin{cases}
 v_q(j),&q\in A_n(j),\\
 v_q(j)+G_q,&q\notin A_n(j),
 \end{cases}
 \qquad
 \mathbb P(G_q=k)=(1-1/q)q^{-k}.
\]
The $G_q$ in this display are independent.
\end{proposition}
\begin{proof}
The event $J_n=j$ is exactly the coordinate cylinder
\[
 Z_q=v_q(j)\quad(q\in A_n(j)),\qquad
 Z_q\ge v_q(j)\quad(q\notin A_n(j)).
\]
Indeed, for $j$ to be an increasing-prime prefix, every prime below its
largest prime must have its specified exact multiplicity, while the
largest prime must occur at least its specified number of times. For
this prefix to be the last one fitting below $n$, no remaining prime
may be at most $n/j$. These are precisely the displayed conditions.
They also cover the case when there is no remaining prime, and the case
$j=1$, where all coordinates must be zero.

Multiplying the coordinate probabilities gives $\sigma_n(j)$, since
the factor $\prod_q q^{-v_q(j)}$ is $1/j$. Conditional independence
and geometric memorylessness give the stated sampling rule. In
particular, $\sum_{j\le n}\sigma_n(j)=1$ without any approximation.
\end{proof}

\begin{corollary}[One-prime coupling with the finite prefix source]
\label{cor:finite-prefix-coupling}
Under the universal semiprime orientation established above, there is a
coupling of $N_n\sim\operatorname{Unif}[n]$ and $J_n\sim\sigma_n$ such
that
\[
 N_n\mid P_nJ_n,
\]
where $P_n$ is either $1$ or a prime divisor of $N_n$.
\end{corollary}
\begin{proof}
For a proper nonempty divisibility upset $U$, its first-entry prefixes
$rp$ have disjoint cylinder events. Moreover
\[
 \{J_n\in U\}
 =\bigcup_{\substack{rp\text{ first-entry prefix}\\rp\le n}}
       \{\text{the source word begins with }rp\}.
\]
To check this equality, a first entry $rp\le n$ is retained in $J_n$,
and any $J_n\in U$ has an earlier or equal first entry. Therefore
\[
 \mathbb P(J_n\in U)
 =\sum_{\substack{rp\text{ first-entry prefix}\\rp\le n}}
        \frac{\alpha_p}{rp}.
\]
The proof of Theorem~\ref{thm:semiprime-reduction}, before replacing
this sum by the larger quantity $\mu(U)$, proves
\[
 \frac{|C(U)\cap[n]|}{n}\le\mathbb P(J_n\in U).
\]
The same weighted Hall argument now applies to the finite source
$J_n\in[n]$ and gives the asserted coupling. The case $n=1$ is
immediate.
\end{proof}

Here is an exact finite procedure for producing a coupling at a specified
$n$. Form a bipartite transportation graph with source atoms $j\in[n]$
of weights $\sigma_n(j)$ and target atoms $m\in[n]$ of weights $1/n$.
Join $j$ to $m$ if either $m\mid j$ or $m/p\mid j$ for some prime
$p\mid m$. All weights are rational with denominator dividing
$L_n=\operatorname{lcm}(1,\ldots,n)$. Indeed, if $q\in A_n(j)$ and
$e=v_q(j)$, then $q^{e+1}\le qj\le n$ when $q\le n/j$; in the
other case $q<P^+(j)$ gives $q^{e+1}\le q^eP^+(j)\le j\le n$.
For $q\notin A_n(j)$, the denominator is only $q^e\le j$.
Consequently multiplying all masses by $L_n$ reduces the problem to
an integer maximum-flow problem;
the corollary guarantees a flow of the full total mass. Normalize such
a flow to sample $(J_n,N_n)$. On each used edge choose $P_n=1$ when
$N_n\mid J_n$; otherwise choose any prime $p\mid N_n$ satisfying
$N_n/p\mid J_n$.

Finally, conditional on $J_n$, sample $M_n$ by the preceding proposition,
independently of $N_n$ given $J_n$. Its unconditional coordinates have
the required independent geometric law, and $J_n\mid M_n$ gives
$N_n\mid P_nM_n$. This procedure retains the entire original source
law, including all values $M_n>n$. The finite maximum-flow construction
is a method of implementation; the existence proof does not require
running it at every cutoff.

\subsection{A prescribed deletion rule using the last two prime factors}
\label{sec:semiprime-deletion-kernel}

The same orientation proves a stronger statement with a fixed randomized
deletion rule.  The rule depends only on the integer being factored, and
not on the ambient cutoff $n$.

\begin{proposition}[A universal last-two-prime deletion kernel]
Let $C=11/10$ and $\alpha_q=\prod_{s<q}(1-1/s)$, with the product over
primes $s$. Define a random residual
$R$ from a positive integer $m$ as follows. If $m=1$ or $m$ is prime,
set $R=1$. Otherwise, write
\[
 m=rpq,\qquad p\le q,
\]
where $p,q$ are the last two factors in the nondecreasing prime word of
$m$, including multiplicities. If $p=q$, set $R=m/p$. If $p<q$, set
\[
 R=\begin{cases}
 m/p=rq,&\text{with probability }\alpha_q\log p/C,\\
 m/q=rp,&\text{with probability }1-\alpha_q\log p/C.
 \end{cases}
\]
For every $n$, when $m$ is uniform on $[n]$, this residual is dominated
by $J_n$ in the divisibility order: there is a coupling with $R\mid J_n$
almost surely.  In particular, there is a coupling with the full
independent-geometric source $M$ for which $R\mid M$, while the deletion
prime has precisely the conditional law just specified.
\end{proposition}

\begin{proof}
The probabilities are valid by the Euler-product bound already used
for the orientation.  Let $U$ be a proper nonempty divisibility upset;
thus $1\notin U$.  The cases $m=1$ and prime $m$ contribute zero to
$\Pr(R\in U)$.  For composite $m=rpq$ as above, split according to
whether $r\in U$.

If $r\in U$, deleting either of the last two factors leaves a multiple
of $r$, so $R\in U$ with probability one.  The first-entry prefix of
$m$ has at least two subsequent prime factors.  Conversely, every
integer with a given first-entry prefix $at$ and a composite
$t$-rough remainder has its last-two prefix in $U$.  Consequently this
part of the unnormalized mass is exactly
\[
 \sum_{\substack{a\notin U,\ at\in U,\ at\le n\\t\ge P^+(a)}}
 C_t\bigl(n/(at)\bigr),
\]
where only first-entry prefixes $at\le n$ are included.

If $r\notin U$, put
\[
 T_r=\{s\le n/r:s\text{ prime},\ s\ge P^+(r),\ rs\in U\}.
\]
The conditional contribution of $m=rpq$ to residual membership in $U$
is exactly the fraction of edge $pq$ assigned by the explicit
orientation to its endpoints in $T_r$.  This assertion also covers a
loop, whose entire unit is assigned to its only endpoint.  Summing
over all pairs $p,q\ge P^+(r)$ with $pq\le n/r$ gives the load into
$T_r$ from the corresponding restricted graph.  Its load is at most
the load into $T_r$ from the full graph, because all assignments are
nonnegative.  Feasibility therefore bounds this part by
\[
 \sum_{s\in T_r}c_s(n/r).
\]
These are loads from all incident edges, including edges with only one
endpoint in $T_r$; no induced-edge restriction is being imposed.

Adding the two categories and using the same cancellation as in the
semiprime reduction gives
\[
 n\Pr(R\in U)
 \le\sum_{\substack{r\notin U,\ rp\in U,\ rp\le n\\p\ge P^+(r)}}
       \left[C_p\bigl(n/(rp)\bigr)+c_p(n/r)\right]
 =n\sum_{\text{first-entry }rp\le n}\frac{\alpha_p}{rp}
 =n\Pr(J_n\in U).
\]
The final equality holds because a word's last prefix of product at
most $n$ lies in $U$ exactly when one of these first-entry prefixes
occurs.  The empty and full upsets give trivial equalities or
inequalities, so all upset inequalities hold.

Both $R$ and $J_n$ have finite support in $[n]$.  Finite weighted Hall,
equivalently Strassen's theorem for the divisibility order~\cite[Theorem~11 and p.~438]{strassen1965}, supplies
a coupling with $R\mid J_n$.  Conditional on $R$, restore a uniform
input $N$ with its joint residual law from the displayed kernel.
For $N>1$ put $P=N/R$, which is the selected prime; for $N=1$ put
$P=1$.  Restoring the geometric source conditional on $J_n$, as in
the preceding construction, gives
$N=RP\mid J_nP\mid MP$ and retains the prescribed conditional
deletion law.
\end{proof}

The transport for this prescribed kernel has real capacities, since
the residual probabilities contain logarithms.  This strengthens the
existence statement but does not alter the earlier rational
construction: the main rational coupling of $N$ and $M$ does not
prescribe this particular deletion kernel.

\subsection{A linear-size rational transport network}
\label{sec:semiprime-linear-network}

The last-two deletion rule has a useful strengthening.  Regard a
nondecreasing prime word as a vertex in the rooted prefix tree, with
parent $a/P^+(a)$ for $a>1$.  Write $a\preceq b$ when the prime word of
$a$ is an initial segment of that of $b$; the empty word $1$ is a prefix
of every word.

\begin{proposition}[Prefix domination and a sparse rational construction]
The prescribed residual in the preceding proposition admits a coupling
with $R\preceq J_n\preceq M$.  Consequently there is a rational coupling
of $N$ and $J_n$ in which, for $N>1$, deleting one of the two largest
prime factors of $N$ leaves a prefix of $J_n$.  For a prime input the
only prime factor is deleted.  Such a coupling is obtained by an integer
max-flow problem with at most $2n+2$ vertices and $5n-1$ arcs.
\end{proposition}

\begin{proof}
Fix a nonempty prefix $a=rp\le n$, where $p\ge P^+(r)$.  Integers whose
prime word begins with $a$ and has at least two further factors
contribute exactly $C_p(n/a)$ to $n\Pr(a\preceq R)$: deleting either of
their last two factors leaves the prefix $a$.  Every other contribution
comes from a word $rs t$ whose last two factors are $s,t\ge P^+(r)$ and
whose retained last factor is $p$.  Its contribution is exactly the
oriented load into vertex $p$ in the semiprime graph at $x=n/r$,
restricted to vertices at least $P^+(r)$.  This also includes a loop
when $p^2\le x$.  Therefore
\[
 n\Pr(a\preceq R)
 =C_p(n/a)+\operatorname{load}^{\mathrm{restricted}}_p(n/r)
 \le C_p(n/a)+c_p(n/r)
 =\frac{n\alpha_p}{a}
 =n\Pr(a\preceq J_n).
\]
These cylinder inequalities give an explicit flow on the finite
prefix tree. Let $\nu$ and $\sigma$ be the residual and source laws,
and let $T_a$ be the subtree rooted at $a$. Put
$F_a=\sigma(T_a)-\nu(T_a)\ge0$, including $F_1=0$ at the root.
Send mass $\sigma(\{a\})$ from an added source to $a$, mass
$\nu(\{a\})$ from $a$ to an added sink, and mass $F_a$ from each
nonroot $a$ to its parent. The partition into child subtrees gives
\[
 \sigma(\{a\})+\sum_{b:\,\operatorname{parent}(b)=a}F_b
 =\nu(\{a\})+F_a.
\]
Thus these nonnegative flows satisfy conservation and have total
value one. The network is acyclic, so following positive-flow arcs
and subtracting the smallest flow on each path gives a finite path
decomposition. Every path pairs a source vertex $j$ with an ancestor
residual $a$. This gives $R\preceq J_n$ with the correct marginals.
Conditional on $R$, restore $N$ from its prescribed joint residual
law. Restoring the geometric source conditionally on $J_n$ then
preserves $J_n\preceq M$ and the conditional deletion law given $N$.

For the rational construction, take one prefix vertex for each
$j\in[n]$ and one target vertex for each $m\in[n]$.  Give the source
arc to $j$ capacity $\sigma_n(j)=\Pr(J_n=j)$, and give each target-to-sink
arc capacity $1/n$.  Add the $n-1$ arcs
$j\to j/P^+(j)$, each with capacity one.  For composite
$m=rpq$, $p\le q$ its last two prime factors, add arcs from $rp$ and
$rq$ to target $m$, using just one arc if $p=q$.  For $m=1$ or prime
$m$, add the arc from prefix vertex $1$ to target $m$.  All these arcs
have capacity one.  The coupling just proved routes one unit through
this network, so its maximum flow equals one.  A path from a source
atom $j$ to a target $m$ selects a permitted residual that is a prefix
of $j$.

Let $Q=\operatorname{lcm}(1,\ldots,n)$.  The source formula
\[
 \sigma_n(j)=\frac1j\prod_{q\in A_n(j)}(1-1/q),\qquad
 A_n(j)=\{q\le n:q\text{ prime},\ q<P^+(j)\ \text{or}\ q\le n/j\},
\]
shows that every $Q\sigma_n(j)$ is an integer.  Indeed, if
$e=v_q(j)$ and $q\in A_n(j)$, the denominator contributes at most
$q^{e+1}$.  When $q\le n/j$, this is at most $jq\le n$.
When $q<P^+(j)$, the larger prime in $j$ gives $q^{e+1}<j\le n$.
For $q\notin A_n(j)$ the denominator contributes only $q^e\le j$.
Thus every denominator divides $Q$, and $n\mid Q$ as well.
Multiplying all capacities by $Q$ and applying integral max flow~\cite{ford-fulkerson1957} gives
the asserted rational coupling.  Its probabilities need not equal the
logarithmic deletion probabilities used to establish feasibility.
There are $2n+2$ vertices and at most
$n+(n-1)+2n+n=5n-1$ arcs.
\end{proof}

The linear bound concerns the number of vertices and arcs. It is not
a bound on bit complexity: the integer denominator $Q$ grows rapidly
with $n$.

\begin{remark}[One common geometric family]
The assertions can be made to hold simultaneously for all cutoffs using one
infinite family $(Z_p)_p$ of independent geometric coordinates.
Sample that family once, set $M_n=\prod_{p\le n}p^{Z_p}$ and form
$J_n$ from its prefix. For each $n$, use an auxiliary independent
uniform random variable to sample $(N_n,R_n)$ from the conditional
kernel given $J_n$ of the prescribed-kernel coupling established
above. Each $N_n$ is uniform
on $[n]$, and each conditional law of $R_n$ given $N_n$ is the same
prescribed deletion rule. The relations
$R_n\preceq J_n\preceq M_n$ hold simultaneously almost surely,
by countable intersection. No temporal relation between the $N_n$
is required or asserted. At $n=1$ all four finite integers equal $1$.
\end{remark}

\begin{remark}[A direct sampler for the prescribed deletion law]
\label{rem:direct-prefix-sampler}
The real-valued coupling for the fixed last-two deletion kernel can also
be sampled directly, without a flow computation.  Let $K(m,a)$ denote
the conditional probability that input $m$ leaves residual $a$ under
that kernel.  For a nonempty prefix $a=rp\le n$, put
\[
 d_a=c_p(n/r),\qquad
 L_a=\operatorname{load}^{\mathrm{restricted}}_p(n/r),
\]
where the graph is restricted to prime vertices at least $P^+(r)$.
Writing $\nu$ for the prescribed residual law and $\sigma$ for the
law of $J_n$, the following identities hold:
\[
 n\nu(\{a\})=L_a,\qquad
 n\nu(T_a)=C_p(n/a)+L_a,\qquad
 n\sigma(T_a)=\frac{n\alpha_p}{a}.
\]
The first identity follows because $R=a$ requires exactly one more
prime factor in $N$ than in $a$; all such inputs are exactly the
incident last-two edges whose oriented output is $a$.  The second is
the prefix-cylinder identity proved above.  Equivalently,
$n\nu(T_a\setminus\{a\})=C_p(n/a)$: the mass assigned to strict
descendants is independent of the orientation, and $d_a/n$ is the
source cylinder mass left after paying that demand.  Consequently the subtree
surplus and the total mass visiting vertex $a$ in the tree flow are
\[
 F_a=\sigma(T_a)-\nu(T_a)=\frac{d_a-L_a}{n},
 \qquad
 I_a=\nu(\{a\})+F_a=\frac{d_a}{n}.
\]
In particular $0\le L_a\le d_a$, and $d_a>0$.  For the last assertion,
if $p^2\le n/r$ the full graph has a loop at $p$, so feasibility gives
$d_a\ge1$.  Otherwise $C_p(n/a)=0$ and
$d_a=n\alpha_p/a>0$.

Sample the independent-geometric source $M$ and form $J_n$.  Starting
at $a=J_n$, stop at a nonroot vertex $a$ with probability $L_a/d_a$;
otherwise move to its prefix parent.  Stop automatically at the root
$1$.  The process terminates after at most $\Omega(J_n)$ parent moves.
The tree conservation identity shows, by induction from its leaves,
that the probability of visiting each nonroot $a$ is $I_a=d_a/n$ and the stopping
mass there is exactly $L_a/n=\nu(\{a\})$.  Thus the stopping vertex
has the prescribed residual law and is a prefix of $M$.

Conditional on stopping at $R=a>1$, choose $N=m\le n$ with probability
\[
 \frac{K(m,a)}{L_a}
       =\frac{K(m,a)}{n\nu(\{a\})}.
\]
Such a stop has positive probability only when $L_a>0$, and the
displayed weights sum to one.  Conditional on stopping at $1$, choose
$N$ uniformly from $\{1\}\cup\{q\le n:q\text{ prime}\}$; indeed
\mbox{$\nu(\{1\})=(\pi(n)+1)/n$}. The resulting joint law is
$\Pr(N=m,R=a)=K(m,a)/n$.  Hence $N$ is uniform, the prescribed
conditional deletion law is retained, and the chosen residual is a
prefix of the original independent-geometric source.  The case $n=1$
is the deterministic root case.  These stopping probabilities are
real-valued; the preceding rational-network construction remains a
separate option when rational finite transport probabilities are
desired.
\end{remark}

\appendix
\section{Exact certificates and reproduction}
\label{sec:proof-reproduction}

The accompanying archive, \path{arratia_orientation_certificate.tar.gz},
contains the source code, directed data, retained logs, and a manifest of
file hashes. This revised manuscript uses the same code and data; the
manuscript snapshot inside that archive predates the present editorial
revision. Its README gives the single command that rebuilds and verifies
the computational part. The required software is Python~3.10 or later
and GCC, or a compatible C++17 compiler supporting 128-bit integers and
the libstdc++ headers. Python's integer and rational arithmetic handle
the remaining certificates. No third-party Python package,
linear-programming solver, random
search, or floating-point sign test is needed to replay the proof.

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.53\textwidth}@{}}
\toprule
Component & Certified content\\
\midrule
\endhead
\path{finite/semiprime_alpha_exact.cpp} &
All $242{,}570{,}204$ required integer comparisons for $py\le10^8$,
using directed products of scale $10^{14}$ and 40-term log series.\\[5pt]
\path{hall/replay_semiprime_orientation.cpp} &
A separate smallest-prime-factor sieve and scale $10^{13}$ with
48-term log series. It covers the same comparisons by checking
$94{,}238{,}544$ rough-count events and monotonicity between events.\\[5pt]
\path{finite/rough_parameter_snapshots.cpp} &
Directed products and elementary symmetric sums, with scale $10^{30}$,
at $4{,}856$ prime endpoints.\\[5pt]
\path{finite/semiprime_parameter_certificate.py} &
Generation of the $14{,}458$ accepted intervals in $3{,}041$
consecutive prime blocks.\\[5pt]
\path{finite/semiprime_parameter_replay.py} &
Independent reconstruction of all $5{,}761{,}455$ primes through
$10^8$, every snapshot, all block and interval coverage, and each
interval inequality. It does not import the interval producer's
acceptance function; it shares the separately audited logarithm helper
with that producer.\\[5pt]
\path{finite/semiprime_small_tails.py} &
The $52$ complete inclusion--exclusion tail inequalities.\\[5pt]
\path{finite/semiprime_bootstrap_endpoint_repair.py} &
All $78{,}867$ reciprocal-prime endpoint comparisons for the $59$
starting primes from $1000$ through $1433$, with its own directed
logarithm implementation. These establish the finite transition to
the published real-domain Chebyshev bound.\\[5pt]
\path{analytic_final_audit/independent_base_57163.py} and
\path{finite/semiprime_base_decimal_replay.py} &
The initial $.57163$ rough-number bound for real $z\ge1000$ and
$z^2\le X\le z^3$: $80{,}000$ interval boxes and separate small-prime
inputs. The replay uses a different prime generator, decimal scale,
logarithm series, exponential series, and arithmetic implementation.\\[5pt]
\path{finite/global_rough_counts.cpp},
\path{finite/semiprime_global_rough_certificate.py}, and
\path{finite/semiprime_global_rough_replay.py} &
Exact semiprime and three-prime-factor counts on $21{,}232$ cells,
covering all $251$ intervals that use the coefficient $.6$. The
independent replay reconstructs all counts and logarithm enclosures;
the largest normalized bound is below $.6-.0076$.\\[5pt]
\path{hall/semiprime_tail_241_constants.py},
\path{root/semiprime_large_u_constants.py}, and
\path{coupling/semiprime_middle_constants.py} &
Outward rational checks of the elementary constants in the analytic
regions, including logarithms, exponentials, Euler-constant bounds,
and the strict final margins.\\
\bottomrule
\end{longtable}

The numerical proof is finite because all unbounded parameter regions
are handled analytically. The finite records do not purport to sample
those unbounded regions. Conversely, a successful finite scan alone
would not imply the theorem without the graph reduction and the
analytic coverage proof.

\subsection{Directed arithmetic}
For $1\le z\le2$ put $w=(z-1)/(z+1)$, so $0\le w\le1/3$. The
positive expansion
\[
 \log z=2\sum_{j=0}^{K-1}\frac{w^{2j+1}}{2j+1}+R_K,
 \qquad
 0\le R_K\le\frac{2w^{2K+1}}{(2K+1)(1-w^2)},
\]
provides rational outward intervals. Dividing an argument by a power
of two reduces to this range, and the corresponding multiple of an
interval for $\log2$ is then added. Positive Taylor series with explicit
geometric bounds on their remainders are used for exponentials and
$I(v)=\sum_{k\ge1}v^k/(k\,k!)$.

Products $\alpha_p$ are enclosed before processing the prime $p$.
Each lower endpoint is multiplied by $(p-1)/p$ and rounded down, and
each upper endpoint is rounded up. For the weighted transfer sum,
the stored prefix consists of lower endpoints term by term; its
difference is consequently a lower bound for the desired interval
sum. In the incoming term, the upper product endpoint and upper
logarithmic sum are used together. This distinction prevents the
invalid subtraction of two independently rounded product-sum
intervals.

The C++ base program's signed intermediates are below $6\cdot10^{37}$
in absolute value, within the signed 128-bit range. A conservative
bound follows without prime-counting approximations: put
$B=10^8/2$ and $D=10^{14}$. The product endpoints are at most $D$,
the weighted prime-prefix sum is at most $BD$, and a prime logarithm
endpoint for $p\le10^4$ is at most $10D$. The incoming logarithmic
sum is at most $10^5D$, which is also below the unsigned 64-bit limit.
Thus the absolute value of every partial sum in the final signed
expression is bounded by
\[
 \bigl(111B+10^6+11\bigr)D^2<6\cdot10^{37}<2^{127}.
\]
Floating-point values in its output are solely readable displays of
slack already certified by an integer sign. The replay uses a
different sieve, scale, series length, and event enumeration.

\subsection{What the certificates establish}
The smallest displayed base slack is about $0.042134$ at $(p,y)=(7,7)$.
The analytic middle proof has its narrowest displayed iteration
margin greater than $7\cdot10^{-6}$ before the final orientation
comparison. The sharp large-$u$ comparison has the exact scaled
margin $15241/5390000$, and the $p\ge241$, $u\ge15$ comparison has
the exact scaled margin $387/10000$.

These margins are included for auditability, not used as substitutes
for the inequalities. The argument relies on the cited unconditional
prime estimates, the explicit mathematical reductions, and
the successful exact comparisons. The Selberg upper bound and its
remainder constants are proved in
Appendix~\ref{sec:self-contained-selberg}; two separate elementary
constant checkers verify its nine small-prime cases and its modulus-$30$
discrepancy. Separate checks covered the first-entry partition, the
core-to-edge injection, all cutoff endpoints and the rounding directions.

\subsection{Lean verification of the coupling theorem}
\label{sec:lean-verification}

The \href{https://github.com/sheilman77/prime_factorizations_formal}{GitHub repository}~\cite{arratia-lean}
contains the formal proof and the scripts for checking it. The project
uses Lean~4.24.0 and Mathlib~4.24.0. Its theorem
\texttt{Arratia.master\_all} proves
\eqref{eq:semiprime-master-inequality} for every prime $p$ and every
real $y\ge p$. The two main estimates in the formal proof meet at
$p=216\,000$. Below this threshold the proof uses a recurrence on a
geometric grid. At and above it the proof uses explicit prime counts
to bound the density of rough numbers. Lean checks its own arithmetic
certificates independently of the programs described earlier in this
appendix.

In the formal coupling a sample is a pair $(M,N)$. Lean proves that
the variables $Z_p=v_p(M)$ are mutually independent with the required
tails and that $M=\prod_{p\le n}p^{Z_p}$ almost surely. The file
\path{ArratiaStatementCheck.lean} checks that the conclusion of
\texttt{Arratia.arratia\_one\_prime} agrees by definition with
\texttt{publicForm} at each positive $n$. The lemma
\texttt{multiplier\_iff} proves the pointwise equivalence on
page~\pageref{sec:lean-equivalence}. The theorem \texttt{equivalent}
proves both implications between \texttt{publicForm} and
\texttt{paperForm}, which includes the explicit multiplier on the
same discrete space. The argument on
page~\pageref{sec:lean-equivalence} also explains the change of
sample space and Arratia's prime-only convention.
For composite $N$, \texttt{Arratia.lastTwoCoupling} also allows deletion
of one of its two largest prime factors. The specific conditional
probabilities in Section~\ref{sec:semiprime-deletion-kernel} remain
outside the formalization.

Clone or download the repository. With Lake and Python~3.10 or later
installed, run the following commands from the project root to build
the proof and check the statements and axioms.
\begin{verbatim}
lake exe cache get
python3 scripts/verify.py --serial
\end{verbatim}
The only axioms reported are \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}.

\section{A direct certificate for the initial rough-number bound}
\label{sec:proof-certified-rough-base}

The initial constant used in the finite Buchstab induction can be
certified without the numerical integration in
\cite[Section~5]{rough-FanPomerance2023}.  The following argument uses
only the explicit prime estimates already recorded, together with a
small prime sieve and rational interval arithmetic.

\begin{lemma}
\label{lem:proof-certified-rough-base}
For every real $z\ge1000$ and $z^2\le X\le z^3$,
\[
 \Phi(X,z-)\le \frac{57163}{100000}\frac X{\log z}.
\]
\end{lemma}

\begin{proof}
Write $A=2.53816$, $\beta=2.3\cdot10^{-8}$, $B=1+\beta$,
$L=\log z$, and $u=\log X/L$.  All decimals below are exact
rationals.  We use Dusart's upper prime-counting estimate and his
three-term lower estimate for arguments at least $88789$~\cite[Corollary~5.2]{rough-Dusart2018},
Lichtman--Pomerance's Proposition~2.1~\cite{rough-LichtmanPomerance2018}, and the corrected Chebyshev
estimate \eqref{eq:proof-theta-error}~\cite[Corollary~11.2]{broadbent2021}.

\paragraph{Small prime inputs.}
The program \path{independent_base_57163.py} reconstructs the primes
through $90000$ and proves the following additional inequalities:
\begin{align}
 \vartheta(z-)&\ge(1-.05442)z
       &&(1000\le z\le2000),\label{eq:certified-small-theta}\\
 \pi(t)&\ge\frac t{\log t}\left(1+\frac1{\log t}\right)
       &&(t\ge1000),\label{eq:certified-two-term-pi}\\
 \pi(t)&\ge\frac t{\log t}
       \left(1+\frac1{\log t}+\frac1{\log^2t}\right)
       &&(t\ge4000).\label{eq:certified-three-term-pi}
\end{align}
For \eqref{eq:certified-small-theta}, it checks $\vartheta(p-)$ at
all $136$ primes from $1009$ through $2003$, including the first
prime beyond $2000$.  Between prime jumps, $\vartheta(t-)/t$
decreases, so these checks cover every real argument in the stated
interval.  For the two prime-counting bounds it checks the continuous
right side at each next prime $p$, against $\pi(p-)$: there are
$8430$ and $8048$ comparisons, respectively, both ending at $88793$.
The two right sides increase on their respective domains, and
Dusart's stronger lower bound applies from $88789$ onward.  This
explicit overlap proves the real-variable statements.

The same program checks $\vartheta(p)<p$ at all $224$ primes
$p<1427$, now using upper logarithm bounds and including the current
prime in $\vartheta(p)$.  Constancy after each prime covers every real
$0<t<1427$.  Lichtman--Pomerance supplies $\vartheta(t)<t$ from
$1427$ through $10^{19}$ and $\vartheta(t)<Bt$ above $10^{19}$.
Thus the global upper estimate $\vartheta(t)\le Bt$ used here also
has a derivation independent of the rough-number paper.

\paragraph{The normalized counting bound.}
The exact prime and semiprime count and the partial summation in
\eqref{eq:orientation-exact-base}--\eqref{eq:orientation-base-formula}
remain valid for $L>6.9$.  Indeed, the weights there are decreasing
since $-1-1/\log t+k/\log(X/t)<0$ for $k\le3$ and $t\ge1000$.
The constant $2$ still includes $1$ and the only possible additional
cube, at $X=z^3$ with $z$ prime.

Let $F_\kappa(L,u,d)$ denote the right side of
\eqref{eq:orientation-base-formula}, with its negative square
replaced by
\[
 -\frac2{u^2L}
       \left(1+\frac2{uL}+\frac{4\kappa}{u^2L^2}\right)^2
\]
and with the endpoint error coefficient there replaced by $d$.
The same derivation gives
\begin{equation}
 \frac{L\Phi(X,z-)}X\le F_\kappa(L,u,d)
 \label{eq:certified-base-F}
\end{equation}
whenever $\vartheta(z-)\ge(B-d)z$.  We may take $\kappa=0$
everywhere by \eqref{eq:certified-two-term-pi}, and $\kappa=1$
when $\sqrt X\ge4000$ by \eqref{eq:certified-three-term-pi}.
The replacement is valid because a lower bound for $\pi(\sqrt X)$
gives an upper bound for $-\pi(\sqrt X)^2/2$.
All positive prime-counting terms use Dusart's upper bound.

Retain $c_1$ and $\omega$ from the middle-range argument and put
\[
 c_2(u)=\frac{A-8+BA\{\log(u-1)+4-u/(u-1)
                      -u^2/[2(u-1)^2]\}}{u^3},
 \qquad R(L)=1+\frac1L+\frac A{L^2}.
\]
The functions $c_1,c_2$ increase on $[2,3]$, and $c_2<0$ there.
For $c_2$, its numerator is negative at $3$, while the derivative
of its variable bracket is
$1/(u-1)+2/(u-1)^2+1/(u-1)^3>0$; differentiating the quotient
then gives the assertion.  Define the following positive terms, which
decrease in both $u$ and $L$ on the present domain:
\[
\begin{split}
 P(L,u,d)={}&\frac{e^{-uL/2}}u
        \left(1+\frac2{uL}+\frac{4A}{u^2L^2}\right)+2Le^{-uL}\\
 &+d\left(\frac1{L(u-1)}+\frac1{L^2(u-1)^2}
                       +\frac A{L^3(u-1)^3}\right).
\end{split}
\]
Expansion of \eqref{eq:certified-base-F} gives
\begin{align*}
 F_\kappa={}&\omega+\beta I_1+\frac{c_1}L+\frac{c_2}{L^2}
 -\frac{8(1+2\kappa)}{u^4L^3}
 -\frac{32\kappa}{u^5L^4}
 -\frac{32\kappa^2}{u^6L^5}\\
 &+\frac{R(L)^2}{2L}e^{-(u-2)L}+P(L,u,d).
\end{align*}

\paragraph{The unbounded range.}
For $z\ge2000$, take $L_0=7.6$ and $d_*=.043624$.
If $2000\le z\le10^8$, taking a left limit in
Lichtman--Pomerance gives
$B-\vartheta(z-)/z\le\beta+1.95e^{-L/2}<d_*$.
If $z\ge10^8$, \eqref{eq:proof-theta-error} gives instead
\[
 B-\vartheta(z-)/z
 \le\beta+.2/L^2+Le^{-L}<d_*.
\]
The last bound is checked at $L=18.4$ and decreases thereafter.
Thus $d_*$ is valid for every $z\ge2000$.

For $c\in\mathbb R$, $K>0$, $v\ge0$, and $L\ge L_0$,
\[
 \frac{c+Ke^{-vL}}L
 \le\max\left\{0,\frac{c+Ke^{-vL_0}}{L_0}\right\}.
\]
To see this, bound the numerator by its value at $L_0$ and
distinguish its sign.  With $K_0=R(L_0)^2/2$, discard $c_2$ and
the other negative powers, combine $c_1/L$ with the positive
$R(L)^2$ term, and bound $\beta I_1\le\beta\log2/2$.  We obtain
the uniform envelope
\begin{equation}
 F_0(L,u,d_*)\le
 \omega(u)+\frac{\beta\log2}2
 +\frac{\max\{0,c_1(u)+K_0e^{-(u-2)L_0}\}}{L_0}
 +P(L_0,u,d_*).
 \label{eq:certified-base-envelope}
\end{equation}

\paragraph{The bounded range.}
For $1000\le z\le2000$, use
$d=.05442+\beta$ and $6.9<L<7.61$.
Take $\kappa=0$ on $2\le u\le2.5$ and $\kappa=1$ on
$2.5\le u\le3$.  The second choice is valid because
\[
 \sqrt X\ge1000^{5/4}>4000,
 \qquad 1000^5>4000^4.
\]
In this range retain all the negative terms in $F_\kappa$.

\paragraph{Directed rational verification.}
Partition $[2,3]$ into $5000$ intervals of length $1/5000$.
For the bounded range also partition $[6.9,7.61]$ at increments
of $.05$ through $7.6$, followed by $7.61$, giving $15$ intervals.
The boundary $u=2.5$ is a partition point.
On a box $[u_0,u_1]\times[L_a,L_b]$, bound
$\omega$ by $(1+\log(u_1-1))/u_0$ and $c_1,c_2$ by their values
at $u_1$.  Divide the $c_1$ bound by $L_a$ if it is nonnegative
and by $L_b$ otherwise.  Use $L_b$ for $c_2/L^2$ and $u_1,L_b$
in all remaining negative powers.  Use $u_0,L_a$ in every positive
term.  The unbounded envelope \eqref{eq:certified-base-envelope}
uses $c_1(u_1)$ and $u_0$ in its positive exponential and in $P$.
These operations give upper bounds throughout each closed box.

All logarithms are enclosed by exact rational atanh partial sums
of $64$ terms, an explicit geometric tail, and final rounding to
the scale $2^{128}$.  Upper bounds for $e^{-x}$ are reciprocals of
downward-rounded sums of $128$ nonnegative terms for $e^x$; no
upper estimate for that Taylor tail is needed.  The resulting
rational comparisons give
\[
\begin{array}{c|r|c}
 \text{region}&\text{intervals or boxes}&\text{certified upper bound}\\\hline
 z\ge2000&5000&.571495134\\
 1000\le z\le2000&75000&.571431467
\end{array}
\]
Both bounds are strictly less than $.57163$.  The program and its
exact rational output are supplied together with
\path{independent_endpoint_check.py}, which supplies its logarithm
and elementary sieve helpers.  The prime-input checks, the
monotonicity sign checks, and every interval comparison are executed
by the certificate.  The overlapping regions and closed endpoints
prove the lemma.
\end{proof}

\section{A self-contained Selberg upper bound with its remainder}
\label{sec:self-contained-selberg}

We prove the precise upper-sieve estimate used in the two tails, including
its weights, strict cutoffs, and remainder constants.  This is the
classical Selberg argument~\cite{selberg1947}, \cite[Theorem~7.1]{friedlander-iwaniec2010} in the special case of sieving the zero
residue class at each prime; compare the formulation in
\cite[equations (5)--(9)]{rough-FanPomerance2023}.

\begin{lemma}[The finite Selberg inequality]
\label{lem:self-contained-selberg}
Let $\mathcal P$ be a finite set of primes, $P_0=\prod_{q\in\mathcal P}q$,
and $\mathcal A$ a finite set of positive integers.  For a real $X>0$,
define $r_h$ by
\[
 \#\{a\in\mathcal A:h\mid a\}=X/h+r_h\qquad(h\mid P_0).
\]
For every real $D>1$, put
\[
 J=\sum_{\substack{d\mid P_0\\d<\sqrt D}}\frac1{\varphi(d)},
 \qquad
 R=\sum_{\substack{h\mid P_0\\h<D}}\tau_3(h)|r_h|,
\]
where $\tau_3(h)$ counts ordered factorizations of $h$ into three
positive factors.  Then
\[
 \#\{a\in\mathcal A:\gcd(a,P_0)=1\}\le X/J+R.
\]
\end{lemma}

\begin{proof}
Write $z=\sqrt D$ and let $\mu$ denote the arithmetic M\"obius
function.  For $d\mid P_0$, set
\[
 G_d=\sum_{\substack{k\mid P_0\\k<z/d\\(k,d)=1}}\frac1{\varphi(k)},
 \qquad
 \lambda_d=
 \begin{cases}
 \displaystyle\frac{\mu(d)dG_d}{\varphi(d)J},&d<z,\\
 0,&d\ge z.
 \end{cases}
\]
We have $J\ge1$ and $\lambda_1=1$.  For $d<z$, every $k$ counted
in $G_d$ and every $m\mid d$ give a divisor $km<z$ of $P_0$.
These products are distinct because $(k,d)=1$ makes $m=\gcd(km,d)$.
Also $\varphi(km)=\varphi(k)\varphi(m)$.  Hence
\[
 J\ge G_d\sum_{m\mid d}\frac1{\varphi(m)}
    =G_d\frac d{\varphi(d)},
 \qquad |\lambda_d|\le1.
\]

For $r\mid P_0$, put $y_r=\mu(r)/(\varphi(r)J)$ if $r<z$, and
$y_r=0$ otherwise.  Since $P_0$ is squarefree, direct substitution gives
\[
 \frac{\lambda_d}{d}
 =\sum_{\substack{r\mid P_0\\d\mid r}}\mu(r/d)y_r.
\]
Finite M\"obius inversion therefore yields
$y_r=\sum_{d\mid P_0,\,r\mid d}\lambda_d/d$.
Using $\gcd(d,e)=\sum_{r\mid d,\,r\mid e}\varphi(r)$, we obtain
\[
 \sum_{d,e\mid P_0}\frac{\lambda_d\lambda_e}{\lcm(d,e)}
 =\sum_{r\mid P_0}\varphi(r)
      \left(\sum_{\substack{d\mid P_0\\r\mid d}}\frac{\lambda_d}d\right)^2
 =\sum_{r\mid P_0}\varphi(r)y_r^2=\frac1J.
\]
The square
$(\sum_{d\mid P_0,\,d\mid a}\lambda_d)^2$ equals $1$ whenever
$\gcd(a,P_0)=1$ and is nonnegative otherwise.  Summing it over
$\mathcal A$ and expanding gives a main term $X/J$, together with
\[
 \sum_{d,e\mid P_0}\lambda_d\lambda_e r_{\lcm(d,e)}.
\]
Nonzero weights have $d,e<z$, so their least common multiple is
strictly less than $z^2=D$.  For a squarefree $h$, exactly
$3^{\Omega(h)}=\tau_3(h)$ ordered divisor pairs have least common
multiple $h$: each prime belongs to the first divisor, the second,
or both.  Restricting the support cannot increase that number.
The bound $|\lambda_d|\le1$ consequently bounds the error above by
$R$, proving the lemma.
\end{proof}

\paragraph{The sieve denominator.}
Put $V=\prod_{q\in\mathcal P}(1-1/q)$ and let $I$ be the part
of $\sum_{d\mid P_0}1/\varphi(d)=V^{-1}$ omitted from $J$.
For every $\epsilon>0$, a termwise Rankin bound gives
\[
 IV\le D^{-\epsilon}
       \prod_{q\in\mathcal P}
          \left(1+\frac{q^{2\epsilon}-1}{q}\right)=:f.
\]
Indeed, every omitted divisor has $d\ge\sqrt D$, and extending
the weighted sum to all divisors only increases it.  Thus $JV\ge1-f$,
and, when $f<1$, the main term is at most $XV/(1-f)$.

\paragraph{An elementary remainder estimate.}
If $r>0$ and $|r_h|\le r$ for every relevant divisor, then
\begin{align*}
 R/r
 &\le\sum_{\substack{h\mid P_0\\h<D}}\tau_3(h)
 =\sum_{j\mid P_0}\tau_2(j)
       \#\{m\in\N:m<D/j,\ jm\mid P_0\}\\
 &\le D\sum_{j\mid P_0}\frac{\tau_2(j)}j
 =D\prod_{q\in\mathcal P}\left(1+\frac2q\right).
\end{align*}
Here $\tau_3=1*\tau_2$, and the number of positive integers below
the real number $D/j$ is at most $D/j$.

We next verify that, for every real $t\ge241$,
\begin{equation}
 K(t):=\prod_{q\le t}\left(1+\frac2q\right)<\log^2t.
 \label{eq:selberg-elementary-product}
\end{equation}
Each factor $(1+2/q)(1-1/q)^2=1-3/q^2+2/q^3$ lies in $(0,1)$.
The product of these factors at $q=2,3,5,7,11,13$ equals
$3317760/11022011$.  For $t\ge285$, the lower Mertens bound
\eqref{eq:proof-mertens-lower}, $e^{-\gamma}>2807/5000$, and
$\log t>5$ therefore imply
\[
 \frac{K(t)}{\log^2t}
 <\frac{3317760}{11022011}
       \left(\frac{5000}{2807}\right)^2
       \left(\frac{50}{49}\right)^2
 =\frac{207360000000000000}{208515251128523339}<1.
\]
For $241\le t<285$, the ratio decreases between prime jumps.
Exact products and lower logarithm enclosures check the nine primes
$241,251,257,263,269,271,277,281,283$; all nine ratios are less
than $.943$.  These comparisons and the rational constants are
recorded in \path{selberg_remainder_constants.py}.

\paragraph{The two applications.}
Fix a prime $p\ge241$ and a real $y>0$.
For all integers through $y$, take $X=y$ and
$\mathcal P=\{q:q<p\}$.  Then $|r_h|\le1$, $V=\alpha_p$, and
\eqref{eq:selberg-elementary-product} gives
\[
 R\le D\prod_{q<p}(1+2/q)<D\log^2p.
\]
This proves \eqref{eq:proof-selberg-all}.

For the second application, take
$\mathcal A=\{n\le y:\gcd(n,30)=1\}$,
$X=4y/15$, and $\mathcal P=\{q:7\le q<p\}$.
For every real $t\ge0$, the count $F_{30}(t)$ of positive integers
through $t$ coprime to $30$ satisfies
\[
 |F_{30}(t)-4t/15|\le14/15.
\]
The residues in a period are $1,7,11,13,17,19,23,29$; between
jumps the discrepancy is affine.  Its values and left limits at
the jumps lie between $-14/15$ and $14/15$, as checked exactly in
the same constants program.  Since every $h\mid P_0$ is coprime
to $30$, the count of its multiples in $\mathcal A$ is $F_{30}(y/h)$.
Thus $|r_h|\le14/15$ for all real cutoffs.

The product of the omitted $2,3,5$ factors is
$\prod_{q=2,3,5}(1+2/q)^{-1}=3/14$.  The cutoff prime $p$ is
also omitted, giving a further factor $(1+2/p)^{-1}<1$.
Consequently
\[
 R<\frac{14}{15}D\,\frac3{14}\log^2p
   =\frac15D\log^2p.
\]
Finally, $XV=(4y/15)\prod_{7\le q<p}(1-1/q)=y\alpha_p$.
The denominator estimate now proves \eqref{eq:proof-selberg-30}.
The restrictions on $D$ stated in the main text are satisfied by
the tail choices; the finite inequality above actually holds for
every $D>1$.

\end{document}